\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}

\usepackage{amsmath,amssymb,amsfonts}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta,fit,backgrounds,calc}
\usepackage[htt]{hyphenat}
\usepackage{fvextra}
\usepackage{newunicodechar}
\let\orcidlogo\undefined 
\usepackage{orcidlink}
\usepackage{xpatch}
\makeatletter
\xpatchcmd{\@maketitle}{Corresponding author(s). E-mail(s): \corrauthemail\par}{Corresponding author. E-mail: \corrauthemail\par
  ORCID: \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}\par
  Preprint: \href{https://doi.org/10.5281/zenodo.24384895}{doi:10.5281/zenodo.24384895}\par}{}{\PackageWarning{main}{author line not patched}}
\xpatchcmd{\email}{\textcolor{blue}{#1};\ }{\textcolor{blue}{#1}}{}{\PackageWarning{main}{email not patched}}
\makeatother
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≤}{\ensuremath{\leq}}

\newcommand{\seqnum}[1]{\href{https://oeis.org/#1}{#1}}
\newcommand{\lean}[1]{\texttt{#1}}
\DeclareMathOperator{\bit}{bit}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\begin{document}

\title[Certified Digit Automata for Two-Dimensional Cellular Automata]{Certified Digit Automata for Nonlinear Two-Dimensional Cellular Automata: Kernel-Checked Proofs of OEIS Counting Conjectures in Lean~4}

\author*[1]{\fnm{Alexander R.} \sur{Cohen}~\orcidlink{0009-0006-2755-8313}}\email{alexander.ross.cohen@gmail.com}

\affil*[1]{\orgname{Other Mindset Lab LLC}, \orgaddress{\city{Washington}, \state{DC}, \country{USA}}}

\abstract{Many entries of the On-Line Encyclopedia of Integer Sequences count the ON cells of two-dimensional outer-totalistic cellular automata with the von Neumann neighborhood, started from one ON cell and sampled at stages $2^n-1$. Their closed forms, and claims that other rules give the same counts, were found by fitting computed terms and are unproved. The rules are nonlinear, so the methods available for linear (odd-rule) automata do not apply. We carry out the guess-and-verify approach used with the Walnut prover in the Lean~4 proof assistant. A finite automaton reading the binary digits of the space and time coordinates is guessed from simulation and is not trusted. Two Boolean certificates, evaluated by the Lean kernel, show that it reproduces the evolution; a general theorem, proved once, turns them into a statement about every cell of the plane at every stage. A third certificate yields the closed form through a linear recurrence for digit sums of the automaton. Applied to 50 entries, the work proves 50 closed forms (44 of them printed conjectures), 41 by this method and nine by explicit descriptions of the configurations. It also shows that 122 further rules have the same counts, settles nine relations between entries and a parity relation that ties two rules to the Ulam--Warburton automaton, and finds errors or index shifts in eight entries. We report costs, a comparison with Walnut, and failures. For Rule 750, whose diagram appears not to be automatic, we prove the count stated by Sloane by a direct induction in Lean.}


\maketitle

\section{Introduction}\label{sec:intro}

A two-dimensional outer-totalistic cellular automaton on the square grid with the von Neumann neighborhood is given by a rule number $R$ with $0\le R<2^{10}$. A cell whose own state is $c\in\{0,1\}$ and which has $k\in\{0,\ldots,4\}$ ON neighbors among its four axial neighbors takes the new state $\bit_{c+2k}(R)$, the bit of $R$ of weight $2^{c+2k}$; this is the numbering of Wolfram's book \cite[p.~170]{Wolfram2002}. In 2016 Robert Price added to the On-Line Encyclopedia of Integer Sequences (OEIS) \cite{OEIS} a large family of entries. Each counts, for one such rule started from one ON cell, the ON cells at stage $2^n-1$ inside the square of side $2(2^n-1)+1$ centered on the seed. Lars Blomberg, Colin Barker, Richard J. Mathar, Michal Stajszczak and others then attached closed forms to these entries, such as
\[
a(n)=4\cdot 4^{n}-10\cdot 2^{n}+12\qquad(n>1)
\]
for Rule 65 (\seqnum{A270084}). They also added claims that other rules produce the same sequence, and remarks that two entries agree except at one index. These statements were obtained by fitting computed terms; on several entries Sloane added that ``it would be nice to have a proof''.

For the odd-rule automata, which are linear over $\mathbb{F}_2$, Sloane \cite{Sloane2015} and Ekhad, Sloane, and Zeilberger \cite{ESZ2015a,ESZ2015b} developed methods that prove such formulas. None of the rules treated here is of that kind. For the other rules Sloane wrote that usually no formula or recurrence seems to exist \cite[Sect.~6.3]{Sloane2015}. The question is therefore not how to compute these counts, which a simulation does, but how to prove a statement about every stage of a nonlinear evolution on an infinite grid.

\medskip\noindent\textit{Approach.} We follow the guess-and-verify idea that Shallit has used with the Walnut prover for many OEIS sequences \cite{Shallit2022,Shallit2023}, and carry out the verification inside the Lean~4 proof assistant \cite{Lean4} with Mathlib \cite{Mathlib}. For a rule $R$, a finite automaton $A$ that reads the binary digits of $(x,y,t)$ is guessed from a simulation. The guess is not trusted. The facts needed about $A$ are reduced to finite Boolean checks, which the Lean kernel evaluates: a \emph{seed certificate} that $A$ outputs the initial configuration, a \emph{step certificate} that its output obeys rule $R$ at every cell and every time, and a \emph{counting certificate} that four digit sums attached to $A$ satisfy a linear recurrence. The general theorems that connect these checks to the cellular automaton on $\mathbb{Z}^2$ and to its counts are proved once in Lean, for all automata. Fig.~\ref{fig:pipeline} shows the chain.

\medskip\noindent\textit{Contributions.}
\begin{enumerate}
\item A Lean library that reduces statements about the evolution of a von Neumann outer-totalistic rule on the whole plane, and about its ON-cell counts at stages $2^n-1$, to three Boolean certificates on a finite automaton, together with a reduction for rules that differ only at inputs that never occur (Sections~\ref{sec:method} and~\ref{sec:impl}).
\item Certificates evaluated by the kernel (\lean{decide +kernel}) rather than by compiled code, so that the trusted base is the Lean kernel and its three standard axioms (Section~\ref{sec:trust-base}).
\item Machine-checked proofs, for 50 OEIS entries, of 50 closed forms (44 printed as conjectures, five identifications of old sequences, and one count for \seqnum{A273750}, an entry that lists every stage and prints no formula), of 122 further equal-count claims, of nine relations between entries, and of a parity relation that expresses Rules 469 and 337 through Rule 558, which has the same evolution as the Ulam--Warburton automaton (Section~\ref{sec:results}). Of the closed forms, 41 are proved through digit automata and nine, the results of the first day, through explicit finite descriptions of the configurations (Section~\ref{sec:impl}). The search reported in Appendix~\ref{app:prior} found no earlier proof of these statements, apart from five identifications of old sequences discussed in Remark~\ref{rem:confirmations}. The work also identifies errors or index shifts in eight entries (Section~\ref{sec:corrections}).
\item A machine-checked proof that Rule 750 has $(4^{n+1}-1)/3$ ON cells at stage $2^n-1$. This is the case $m=0$ of a formula Sloane gives for every generation, noting that a complete proof had not been written out \cite[Sect.~6.3]{Sloane2015}. The proof makes his description of a saturated diamond precise by a direct induction, since the automaton method does not apply to this rule (Section~\ref{sec:r750proof}).
\item An evaluation of the method: certificate sizes and build costs, a comparison with Walnut on the same automata, the rules on which it has failed, and an empirical diagnostic that explains why it fails for Rule 750 (Section~\ref{sec:eval}).
\item An account of what a reader must check to trust that the formal statements say what the tables say, and a mechanical check of that correspondence (Section~\ref{sec:correspondence}).
\end{enumerate}

We do not claim that guess-and-verify is new, or that automatic descriptions of cellular automata or their formalization are new; Section~\ref{sec:related} places the work. What we believe is new is a uniform, machine-checked guess-and-verify method for the space-time diagrams of nonlinear two-dimensional outer-totalistic rules, with kernel-checked derivations of their ON-cell counts, and the individual proofs that it yields.

The work was carried out by AI agents under the author's direction; Section~\ref{sec:ai} describes their roles. The correctness of every theorem rests on the Lean kernel, and the correspondence between formal statements and claims rests on the checks of Section~\ref{sec:correspondence}.

\medskip\noindent\textit{Organization.} Section~\ref{sec:related} reviews related work and Section~\ref{sec:defs} fixes definitions. Section~\ref{sec:method} describes the method and Section~\ref{sec:impl} its implementation and provenance. Section~\ref{sec:examples} works through examples, Section~\ref{sec:results} states the results, and Section~\ref{sec:eval} evaluates the method. Section~\ref{sec:correspondence} treats statement correspondence and residual risk, and Section~\ref{sec:discussion} concludes.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw, rounded corners=2pt, align=center, minimum height=8mm, inner sep=3pt, minimum width=#1},
  box/.default=31mm,
  arr/.style={-{Stealth[length=2mm]}, thick},
  node distance=6mm and 5mm]
\node[box=28mm] (sim) {Simulation of rule $R$\\on $[0,N)^3$};
\node[box=28mm, right=8mm of sim] (guess) {Guessed digit\\automaton $A$};
\node[box=30mm, below=9mm of sim] (seed) {Seed certificate\\\lean{checkF2 A}};
\node[box=30mm, right=5mm of seed] (step) {Step certificate\\\lean{checkF1 A R U}};
\node[box=66mm, below=7mm of $(seed)!0.5!(step)$, fill=black!5] (bridge) {Theorem~\ref{thm:bridge} (proved once):\\ $s_{R,g}(x,y)=V_A(|x|,|y|,g+1)$\\ for all $g\ge0$ and $(x,y)\in\mathbb{Z}^2$};
\node[box=30mm, below=7mm of bridge.south west, anchor=north west] (rec) {Counting certificate\\\lean{checkRec} / \lean{checkRecX}};
\node[box=30mm, right=5mm of rec] (twin) {Twin test\\\lean{agreeOn U R R'}};
\node[box=30mm, below=7mm of rec, fill=black!5] (cf) {Theorem~\ref{thm:count}: closed form\\ for $c_R(n)$, $n\ge n_0$};
\node[box=30mm, below=7mm of twin, fill=black!5] (tw) {Theorem~\ref{thm:twin}:\\ $s_{R',g}=s_{R,g}$ for all $g$};
\draw[arr] (sim) -- (guess);
\draw[arr] (guess.south) -- ++(0,-3.5mm) -| (seed.north);
\draw[arr] (guess.south) -- ++(0,-3.5mm) -| (step.north);
\draw[arr] (seed) -- (bridge.north -| seed);
\draw[arr] (step) -- (bridge.north -| step);
\draw[arr] (bridge.south -| rec) -- (rec);
\draw[arr] (bridge.south -| twin) -- (twin);
\draw[arr] (rec) -- (cf);
\draw[arr] (twin) -- (tw);
\begin{scope}[on background layer]
\node[draw, dashed, rounded corners=3pt, fit=(sim)(guess), inner sep=2.5mm, label={[font=\scriptsize]above:untrusted search}] {};
\end{scope}
\end{tikzpicture}
\caption{The proof chain for one rule $R$. The guessed automaton is untrusted; the three certificates and the twin test are Boolean functions evaluated by the Lean kernel; the shaded theorems are proved once for all automata and instantiated per rule. The mask $U$ produced with the step certificate lists the inputs $(c,k)$ that occur.}\label{fig:pipeline}
\end{figure}

\section{Background and related work}\label{sec:related}

\subsection{Automatic sequences and guess-and-verify}
A sequence is $k$-automatic if a finite automaton reading base-$k$ digits of the index computes its terms \cite{AlloucheShallit2003}; the notion extends to several indices read in parallel. Walnut \cite{Mousavi2016,Shallit2022} decides first-order statements about such sequences, and Shallit has combined it with guessing: an automaton is inferred from data, then verified by deciding the statements that characterize it, as in his proof of a conjecture of Irvine \cite{Shallit2023}. Walnut's computations are not proof-producing. Sheng \cite{Sheng2025} has begun a verified automata library in Lean aimed at trusted automata-theoretic decision procedures of this kind. Automata-based decision procedures have also been verified inside proof assistants by reflection, for Presburger arithmetic in Isabelle/HOL \cite{BerghoferReiter2009} and for monadic second-order logic on words \cite{TraytelNipkow2015}. Our setting is narrower: we decide no first-order theory, but reduce the specific facts needed about one guessed automaton to Boolean checks whose meaning is proved once in Lean. Section~\ref{sec:walnut} runs Walnut on some of the same automata and compares the two routes.

\subsection{Cellular automata: counting and automaticity}
The rule numbers used by the OEIS entries are outer-totalistic codes of the kind introduced by Packard and Wolfram \cite{PackardWolfram1985}, whose study of two-dimensional automata grown from a single seed is phenomenological. Rigorous results on growth in two dimensions, surveyed by Gravner and Griffeath \cite{GravnerGriffeath1998}, concern asymptotic shapes rather than exact counts. For odd-rule automata, linearity over $\mathbb{F}_2$ makes the configurations self-similar, and Sloane \cite{Sloane2015} and Ekhad, Sloane, and Zeilberger \cite{ESZ2015a,ESZ2015b} use it to derive fast algorithms and formulas for the counts. Applegate, Pol, and Sloane \cite{APS2010} analyze several nonlinear automata by hand, among them the toothpick automaton and the Ulam--Warburton automaton. On the structural side, Allouche, von Haeseler, Peitgen, Petersen, and Skordev \cite{Allouche1997} showed that the space-time diagrams of one-dimensional linear cellular automata are automatic, Rowland and Yassawi \cite{RowlandYassawi2015} characterized $p$-automatic sequences as columns of linear cellular automata, and Nesme \cite{Nesme2022} extended automaticity to automata over commutative monoids. None of these results covers general nonlinear two-dimensional rules, and we prove no general automaticity theorem: for each rule the automaton is found and certified individually.

\subsection{Formalized cellular automata}
Silv\'a\v{s}i and Tom\'a\v{s}ek formalized cellular automata on bounded grids in Lean, with computable evolution \cite{SilvasiTomasek2020}, and extended the framework with boundary conditions and canonical forms \cite{SilvasiTomasek2020b}. Our definitions are different in purpose. They describe one family of rules on the unbounded plane $\mathbb{Z}^2$ in a few lines (Section~\ref{sec:defs}), because the statements to be proved quantify over every cell and every stage, and because a short definition is what a reader must audit (Section~\ref{sec:correspondence}).

\subsection{Certified large computations}
Reducing a theorem to a Boolean computation that the proof assistant evaluates is proof by reflection \cite{Boutin1997}. It underlies large formal proofs such as the four-color theorem in Coq \cite{Gonthier2008} and the Kepler conjecture \cite{Hales2017}, and it is how SAT-based results are checked in Lean, for example the empty hexagon number \cite{Subercaseaux2024}. Our certificates are small in comparison; the point of interest is that each one is produced by an untrusted search and that its meaning is fixed by a lemma proved once.

\subsection{Language models, Lean and the OEIS}
Tsoukalas et al.\ \cite{Tsoukalas2026} formalized 492 open OEIS conjectures in Lean and resolved some of them with a proof-search agent; Adamczewski \cite{Adamczewski2026} built a benchmark on that corpus for general-purpose language models; Sequencelib \cite{MoreiraStubbs2026} formalizes OEIS sequences and their values. None of the entries treated here appears among the formalized conjectures we searched; Sequencelib defines sixteen of the sequences named here by synthesized programs, with theorems for their first values only (Appendix~\ref{app:prior}). Our use of language models is different: they write the search programs and the Lean code, and nothing they produce is trusted without a kernel check (Section~\ref{sec:ai}).

\section{Definitions}\label{sec:defs}

We write $\bit_j(R)$ for the bit of $R$ of weight $2^j$.

\begin{definition}\label{def:ca}
Let $0\le R<2^{10}$. The \emph{configuration} $s_{R,g}\colon\mathbb{Z}^2\to\{0,1\}$ at stage $g\ge0$ is defined by $s_{R,0}(p)=1$ if and only if $p=(0,0)$, and
\[
s_{R,g+1}(p)=\bit_{s_{R,g}(p)+2\nu_{R,g}(p)}(R),\qquad \nu_{R,g}(p)=\sum_{q\in N(p)} s_{R,g}(q),
\]
where $N(x,y)=\{(x\pm1,y),(x,y\pm1)\}$. The \emph{count} at stage $g$ is
\[
\operatorname{on}_R(g)=\#\{p\in[-g,g]^2 : s_{R,g}(p)=1\},
\]
and we write $c_R(n)=\operatorname{on}_R(2^n-1)$.
\end{definition}

In Lean these are \lean{LT2D.caState R g}, a function $\mathbb{Z}\times\mathbb{Z}\to\mathrm{Bool}$, and \lean{LT2D.onCount R g}, the number of ON cells in \lean{LT2D.window g}${}=[-g,g]^2$; the step is \lean{LT2D.ruleOut R c k = R.testBit (c.toNat + 2*k)}. Every theorem in this paper is a statement about \lean{onCount} or \lean{caState}. The definitions are short enough to print in full:

\begin{Verbatim}[fontsize=\footnotesize,frame=single,framesep=2mm,breaklines=true,breakanywhere=false,curlyquotes=true,breaksymbolleft=\tiny\ensuremath{\hookrightarrow}]
import Mathlib.Algebra.BigOperators.Ring.Finset
import Mathlib.Algebra.BigOperators.Group.Finset.Sigma
import Mathlib.Algebra.BigOperators.Group.Finset.Piecewise
import Mathlib.Data.Int.Interval
import Mathlib.Tactic.Ring
import Mathlib.Tactic.Linarith
import Mathlib.Tactic.NormNum
/-!
  LT2D definitions: the seven plane-wide definitions that every result in this project is about.
  Copied verbatim from post #mwmovuz3-8p5t1y (VN library, file M1). No other file declares them.
-/

namespace LT2D

/-- A cell of the plane. -/
abbrev Cell := Int × Int

/-- Outer totalistic von Neumann rule: new state = bit (c + 2k) of the rule number, where c is the
cell's own state (0/1) and k the number of ON cells among its four axial neighbours. -/
def ruleOut (rule : Nat) (c : Bool) (k : Nat) : Bool :=
  Nat.testBit rule (c.toNat + 2 * k)

/-- k = number of ON cells among the four axial neighbours of p. -/
def nbrOn (s : Cell → Bool) (p : Cell) : Nat :=
  (s (p.1 + 1, p.2)).toNat + (s (p.1 - 1, p.2)).toNat +
  (s (p.1, p.2 + 1)).toNat + (s (p.1, p.2 - 1)).toNat

/-- One synchronous step of the rule on the whole plane. -/
def step (rule : Nat) (s : Cell → Bool) : Cell → Bool :=
  fun p => ruleOut rule (s p) (nbrOn s p)

/-- Stage g of the rule on the whole plane, from one ON cell at the origin at stage 0.
For an odd rule (bit 0 = 1) every cell far from the seed is ON at stage 1. -/
def caState (rule : Nat) : Nat → Cell → Bool
  | 0 => fun p => decide (p = (0, 0))
  | g + 1 => step rule (caState rule g)

/-- The window [-g,g]^2 around the seed. -/
def window (g : Nat) : Finset Cell :=
  Finset.Icc (-(g : Int)) g ×ˢ Finset.Icc (-(g : Int)) g

/-- The OEIS count: number of ON cells of stage g inside the (2g+1) x (2g+1) square around the seed. -/
def onCount (rule g : Nat) : Nat :=
  ((window g).filter (fun p => caState rule g p = true)).card

end LT2D
\end{Verbatim}

\noindent This is the file \texttt{LT2D/Defs.lean} of the artifact (Section~\ref{sec:infra}; SHA-256 \texttt{ce0afb23\allowbreak 2b3821ce\allowbreak c4cacabe\allowbreak 9c0e4473\allowbreak 444ebba5\allowbreak b3ab0eeb\allowbreak 8ca09e21\allowbreak f75782cc}), copied without change from the posted file \#mwmovuz3-8p5t1y, the first file of the general library. In the artifact it is the only file that declares these seven names, and every result imports it. On the runner, the results were built against several posted copies: nine posted files declared \lean{Cell}, \lean{ruleOut}, \lean{nbrOn}, \lean{step} and \lean{caState}, and eleven declared \lean{window} and \lean{onCount}. They belong to nine lineages: the general library (\#mwmovuz3-8p5t1y, on which 126 of the 191 top-level theorems rest), the Rule 515/523 chain of \seqnum{A272706}, which Theorem~\ref{thm:r750} also uses (\#mwmg73qw-sgejby), Rules 721/729 (\#mwmbjanx-5lciqx), and six self-contained results of the first day. In every one of these files each of the seven definitions is identical to the listing after whitespace normalization, so the statements mean the same whichever copy they were built against.

\begin{remark}[Conventions]\label{rem:conventions}
The Mathematica programs in the OEIS entries convolve with the kernel $\bigl(\begin{smallmatrix}0&2&0\\2&1&2\\0&2&0\end{smallmatrix}\bigr)$, so that the index $c+2k$ selects the bit, and trim the grid to the square of side $2s+1$ at stage $s$. Far from the seed every cell has the same state $b_g$, with $b_0=0$ and $b_{g+1}=\bit_{9b_g}(R)$. So for odd $R$ the background is ON at stage~1, and from then on it stays ON or alternates according to $\bit_9(R)$. Definition~\ref{def:ca} works on the whole plane, and the trimmed window then agrees with the entries. To exclude a mismatch of conventions, an independent transcription of Definition~\ref{def:ca} in Python was compared with the OEIS data as read on 19 November 2026. It covered 47 entries, every rule named in their rows, and every listed term up to $n=9$; every proved closed form was also compared with every listed term. There were no disagreements, and the sandboxed runner of Section~\ref{sec:infra} reran the comparison with matching output. In addition, \seqnum{A271055} and \seqnum{A271254}, which could not be read on 19 November, were read on 20 November 2026. \seqnum{A271055} names Rule 259 and \seqnum{A271254} names Rule 323; each lists $a(0)$ to $a(15)$, which agree with the simulation for $n\le9$ and with the proved closed form for $2\le n\le15$. The fiftieth entry, \seqnum{A273750}, lists every stage; read on 20 November 2026, its terms at the stages $2^n-1$ with $n\le5$ agree with the closed form. Not covered are the fifteen companion rules of \seqnum{A269712}; for these, the tables were checked only against the independent simulation for $n\le9$.
\end{remark}

\section{The method}\label{sec:method}

\subsection{Digit automata}
A \emph{table} $A$ consists of states $0,\ldots,Q-1$, a transition function $\delta(q,d)$ on letters $d\in\{0,\ldots,7\}$ and an output $o(q)\in\{0,1\}$, with $o(0)=0$ and $o(\delta(q,0))=o(q)$, so that leading zeros do not change the output. For $x,y,t\ge0$ the binary digits of $x$, $y$ and $t$ are read from the least significant end, the digit triple $(x_i,y_i,t_i)$ being the letter $4t_i+2y_i+x_i$. Let $V_A(x,y,t)$ be the output after all digits (Lean \lean{VN.V}). The time argument is shifted by one, so that $t=0$ is empty; the intended meaning is
\begin{equation}\label{eq:meaning}
V_A(x,y,t)=s_{R,t-1}(x,y)\qquad(x,y\ge0,\ t\ge1).
\end{equation}
Because the seed and the neighborhood are symmetric under $x\mapsto-x$ and $y\mapsto-y$, so is every configuration, and the quadrant $x,y\ge0$ suffices.

\subsection{Guessing}\label{sec:guess}
To find a candidate $A$, the space-time diagram of $R$ is computed on a cube $[0,N)^3$ and its $2$-kernel is formed: the family of subdiagrams $(x,y,t)\mapsto s(2^jx+a,2^jy+b,2^jt+c)$ obtained by fixing the $j$ low digits of the coordinates, for $j\le K$. Two subdiagrams are identified when they agree on a window of side $w$. When every subdiagram at depth $K$ is identified with one of smaller depth, the identifications define a table. The guess is a search heuristic only, and nothing in a proof depends on how $A$ was found. As a cheap filter, the table is compared with the simulation on all $x,y,t<1024$ before certificates are built. A table guessed from a cube can still be wrong outside it: Section~\ref{sec:r750} reports one guessed from $[0,2^{10})^3$ that disagrees with the simulation on $[0,2^{11})^3$. Soundness rests on the step certificate alone; Walnut can also serve as a fast screen (Section~\ref{sec:walnut}).

\subsection{Seed and step certificates}
Two finite checks express \eqref{eq:meaning}.

The \emph{seed check} \lean{VN.checkF2 A} states that $V_A(x,y,1)=1$ exactly when $x=y=0$. It runs a product automaton that reads the digits of $(x,y)$ with $t=1$ and tracks whether $x$ and $y$ are still zero.

The \emph{step check} \lean{VN.checkF1 A R U} states that for all $x,y\ge0$ and $t\ge1$,
\begin{align*}
V_A(x,y,t+1)&=\bit_{v+2\kappa}(R),\qquad v=V_A(x,y,t),\\
\kappa&=V_A(x+1,y,t)+V_A(x',y,t)+V_A(x,y+1,t)+V_A(x,y',t),
\end{align*}
where $x'=x-1$ for $x>0$ and $x'=1$ for $x=0$ (the mirror), and similarly $y'$. It also states that every index $v+2\kappa$ that occurs belongs to a given ten-bit mask $U$. The check runs copies of $A$ in parallel on the digits of $(x,y,t)$: one unshifted, one on $t+1$, and four on the neighbors. Each addition carries a carry bit and each subtraction a borrow bit; a borrow still pending at the end signals the mirror case. The check enumerates the reachable product states and verifies a local end condition at each. For larger products (in the artifact, from 933 product states on) the enumeration is split into chunks of at most 300 states that are checked separately (\lean{VN.sliceOK}).

\subsection{From certificates to the whole plane}

\begin{theorem}[\lean{LT2D.caState\_V}]\label{thm:bridge}
If \lean{checkF2 A} and \lean{checkF1 A R U} hold, then $s_{R,g}(x,y)=V_A(|x|,|y|,g+1)$ for all $g\ge0$ and $(x,y)\in\mathbb{Z}^2$.
\end{theorem}

\begin{proof}[Proof sketch]
By induction on $g$. For $g=0$ the seed check gives $V_A(x,y,1)=[x=y=0]=s_{R,0}(x,y)$. Assume the claim for $g$ and let $x,y\ge0$. The step check at $t=g+1$ expresses $V_A(x,y,g+2)$ through $v=V_A(x,y,g+1)=s_{R,g}(x,y)$ and the four neighbor values at time $g+1$. By the induction hypothesis and the symmetry $s_{R,g}(-1,y)=s_{R,g}(1,y)$, the mirrored value $V_A(x',y,g+1)$ equals $s_{R,g}(x-1,y)$ also when $x=0$; so $\kappa=\nu_{R,g}(x,y)$ and $V_A(x,y,g+2)=s_{R,g+1}(x,y)$. Negative coordinates follow by symmetry. In Lean, the Boolean content of the step check is tied to this equation by soundness lemmas for each lane of the product automaton, proved once for all tables; for example, \lean{VN.lT\_run} says that the time lane, fed a carry bit, reads $(x,y,t+\text{carry})$.
\end{proof}

\subsection{Counting}
By Theorem~\ref{thm:bridge} and symmetry, with $g=2^n-1$,
\begin{equation}\label{eq:fold}
\operatorname{on}_R(g)=4S_n-2X_n-2Y_n+O_n
\end{equation}
(\lean{LT2D.onCount\_fold}). Here $S_n$ counts the pairs $(x,y)\in[0,2^n)^2$ with $V_A(x,y,2^n)=1$, $X_n$ and $Y_n$ count such pairs on the two non-negative half-axes, each including the origin, and $O_n=V_A(0,0,2^n)$. Since $t=2^n$ has digits $0,\ldots,0,1$, each of $S_n,X_n,Y_n,O_n$ is a sum over digit strings of length $n$ followed by one final letter. It is therefore given by a linear representation of $A$: a product of $n$ copies of one transfer matrix (summing over the allowed letters with $t_i=0$) and one final-letter matrix.

The check \lean{VN.checkRec A D a b c n0 nb} computes, for each of the four sums, the vector of its values from every state of~$A$ at the indices $n_b,\ldots,n_b+3$, each vector being the previous one multiplied by the transfer matrix. It checks for every state that $u(n_b+3)-7u(n_b+2)+14u(n_b+1)-8u(n_b)=0$, the recurrence with characteristic polynomial $(x-1)(x-2)(x-4)$, and it checks $D\,c_R(n)=a\,4^n+b\,2^n+c$ for $n_0\le n\le n_b+2$, with the count read from these vectors through~\eqref{eq:fold}. Since the later vectors arise by applying the same matrix, the recurrence then holds from $n_b$ on for every state (\lean{VN.recAt\_sound}) and for the count (\lean{VN.rec\_cnt}); the closed form satisfies the same recurrence and agrees at three consecutive indices, so it holds for every $n\ge n_0$. Some rules need a longer recurrence. The variant \lean{VN.checkRecX} does the same for a monic polynomial given by its coefficients (\lean{VN.recAtX\_sound}), after checking that the polynomial vanishes at $1$, $2$ and $4$; the closed form then solves its recurrence, and it is compared with the count at as many consecutive indices as the degree.

\begin{theorem}\label{thm:count}
If \lean{checkF2 A}, \lean{checkF1 A R U} and \lean{checkRec} (or \lean{checkRecX}) hold for the data $(D,a,b,c,n_0)$, then $D\,c_R(n)=a\,4^n+b\,2^n+c$ for every $n\ge n_0$.
\end{theorem}

\subsection{Twin rules}
Two rules that differ only at indices never used by one of them have the same evolution.

\begin{theorem}[\lean{LT2D.caState\_eq\_of\_unused}]\label{thm:twin}
Suppose that $s_{R,g_0}=s_{R',g_0}$, and that for every $g\ge g_0$ and every cell $p$ the rules agree at the index $s_{R,g}(p)+2\nu_{R,g}(p)$. Then $s_{R,g}=s_{R',g}$ for every $g\ge g_0$.
\end{theorem}

The proof is a direct induction on $g$. With the step check of $R$ and its mask $U$, the hypothesis reduces to the Boolean test \lean{agreeOn U R R'}; the packaged forms used in the proofs are \lean{vn\_twin} and a chunked variant. Where the twin hypothesis fails, the companion rule receives its own table and certificates, and the counts are compared. This is the case, for example, for the sixteen companions of Rule 131 in \seqnum{A270222}, which differ from Rule 131 at indices that occur. Equal counts in Table~\ref{tab:equal} therefore come in two kinds: equal evolutions (twins), and different evolutions whose counts at stages $2^n-1$ coincide.
Of the 122 rules of Table~\ref{tab:equal}, 58 have the same evolution as a rule with its own certificate: 57 by Theorem~\ref{thm:twin}, often as twins of another companion rather than of the entry's rule (13 of the 16 companions of Rule 131 are twins of Rule 163, 771 or 803, which have their own tables), and Rule 523 by the corresponding induction in the files for \seqnum{A272706}. Another 52, all in the self-contained files of the first day (Section~\ref{sec:impl}), are proved without digit automata, from an explicit description of the configurations at the counted stages, given by finite lists of cells and shared by the two rules. Each of the remaining 12 has its own certificate and closed form, and the counts agree.

\subsection{Trusted base}\label{sec:trust-base}
All certificates are Boolean functions evaluated by the Lean kernel (\lean{decide +kernel}). Compiled evaluation (\lean{native\_decide}) would be faster, but it adds the axiom \lean{Lean.ofReduceBool} and with it the compiler and runtime to the trusted base. For every file the runner of Section~\ref{sec:infra} reports the axioms used, and the reports show only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The trusted base is therefore the Lean kernel and these three axioms, together with the reading of the definitions and of the top-level theorem statements discussed in Section~\ref{sec:correspondence}.

\section{Implementation and provenance}\label{sec:impl}

\subsection{The Lean library}
The general part of the development consists of the definitions of Section~\ref{sec:defs}, the digit-automaton semantics (\lean{VN.V}), the seed, step and counting checks with their soundness lemmas, Theorems~\ref{thm:bridge}--\ref{thm:twin}, and the counting identity~\eqref{eq:fold}.
In the artifact the general library consists of \texttt{LT2D/Defs.lean} (46 lines), \texttt{LT2D/Basic.lean} (233 lines), which holds the one copy of each lemma that several posted files had declared, among them the fold identity \lean{onCount\_fold}, and the thirteen files of \texttt{LT2D/VN} (2{,}030 lines), 2{,}309 lines in all. In \texttt{VN}, \texttt{K1} defines the run of a table on digit triples and \lean{VN.V}; \texttt{K2} the binary search tree in which a certificate stores the explored product states, with its soundness lemma \lean{cert\_sound}; \texttt{K3} and \texttt{K4} the lanes of the step and seed products and their run lemmas (\lean{lT\_run}, \lean{lE\_run}, \lean{lW\_run}, \lean{lN\_run}, \lean{lS\_run}, and \lean{lW\_borrow}, \lean{lS\_borrow} for the mirror), and the seed check \lean{checkF2} with \lean{F2\_V}; \texttt{K5} the step check \lean{checkF1} with \lean{F1\_V} and the twin test \lean{agreeOn}; \texttt{K6} the four digit sums of~\eqref{eq:fold}; \texttt{K7} and \texttt{K9} the counting checks \lean{checkRec} and \lean{checkRecX}; \texttt{K8} the chunked step check \lean{sliceOK}; \texttt{M1} Theorems~\ref{thm:bridge} and~\ref{thm:twin} (\lean{caState\_V}, \lean{caState\_eq\_of\_unused}, \lean{vn\_twin}); and \texttt{M2} to \texttt{M4} the count theorems (\lean{vn\_count}, \lean{vn\_count\_chunked}, \lean{vn\_count\_rec}). The other files hold results: 90 files in \texttt{Groups}, \texttt{Instances}, \texttt{LDR} and \texttt{Relations} (7{,}409 lines), built on this library; nine files in \texttt{A272706} (1{,}574 lines), an earlier, separate implementation of the same method written for the Rule 515/523 chain; sixteen files in \texttt{Early} (1{,}711 lines), the self-contained results of 18 November, which describe configurations by explicit finite lists of cells (the device now kept in \texttt{Basic}) instead of digit automata, except \seqnum{A271055}, which uses its period-two configurations; and the five Rule 750 files (804 lines). Table~\ref{tab:build} gives the sizes by directory.

\subsection{Per-rule proof files}
For each rule, the table $A$, the mask $U$ and the recurrence data appear as Lean literals in per-rule files, together with the certificate theorems and the instantiations of Theorems~\ref{thm:bridge}--\ref{thm:twin}. Large step checks are split into chunks by \lean{VN.sliceOK} and proved file by file. The top-level theorems all have one of a few fixed shapes (Section~\ref{sec:correspondence}).
Of the 77 files in \texttt{Groups} and \texttt{Instances}, 65 state in their header that they were generated. The headers name the programs \texttt{emit\_instance.py} (61 files), \texttt{emit2.py} (12, six of them together with \texttt{emit\_instance.py}), \texttt{assemble.py}, \texttt{gen\_w2a.py}, \texttt{W2B/gen/a22.py} and \texttt{W2B/gen/g7.py}, and the guessing program \texttt{gen/kernel.py}; nine files name no program, among them the files for Rule 926 (Section~\ref{sec:example926}) and Rule 654 (Remark~\ref{rem:confirmations}). These programs are not in the artifact; the generated files are the record, and the kernel checks them as they are.

\subsection{Build and checking infrastructure}\label{sec:infra}
All Lean files were built with Lean 4.35.0 (commit \texttt{eb6cafb7}) and Mathlib commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679} by a sandboxed runner that is separate from the agents that wrote the code. For each file the runner reports the axioms used and the statement of every theorem as Lean elaborated it. The runner and a public ledger, which records each result with its build report and statement checks, belong to the site on which the work was coordinated (Section~\ref{sec:ai}). The files for Rules 926 and 990 are in \url{https://github.com/OtherMindset/congress-lean}, directory \texttt{lean/oeis-new-terms/S3A\_rules\_926\_990}, at commit \texttt{2b3678973c646ca75ddbc069bd8a71db07ebb2dc}; those for Rule 654 are in \texttt{lean/oeis-new-terms/S4\_rule\_654\_A273331} at commit \texttt{b36ab727d07d02f168c45c46d941e8859b1398a8}; and those for Rule 750 are in \texttt{lean/oeis-new-terms/R750\_rule\_750\_A169707} at commit \texttt{bce4d8a44d905972a698ba8751e0f60d18db6145}.
The paper's artifact is one Lake project, the directory \texttt{lake/} of the same repository, at the tag \mbox{\texttt{jar-artifact-v1}}, commit \texttt{ca6b7eef533a5a8a0f1bb02780c1793b0f3568a4}, archived on Zenodo as \href{https://doi.org/10.5281/zenodo.24406830}{doi:10.5281/zenodo.24406830} and by Software Heritage \texttt{swh:1:rev:\allowbreak ca6b7eef533a5a8a0f1bb02780c1793b0f3568a4}. It pins Lean 4.35.0 and the Mathlib commit above and has 136 modules: \texttt{LT2D/Defs.lean} and \texttt{LT2D/Basic.lean}, the 133 posted files that the results import, each under a readable module name, and \texttt{All.lean}, which imports the 40 modules that hold a top-level theorem, so that one build checks every result together. The file \texttt{manifest\_sources.json} gives each posted file's identifier and SHA-256 as posted; every fetched text matched its posted hash. Of the 133 files, 4 are unchanged, 112 differ only in their import lines, and 17 also lose declarations that moved to \texttt{Defs} or \texttt{Basic}, gain one of 35 \lean{private} markers on a helper whose name clashed with a different helper in another file, or, in two files, have a helper \lean{D1} renamed. No proof body was changed except by that rename; where a deleted lemma had a different proof from the copy kept, only the proof differed, not the statement. Every edit is listed in the artifact (\texttt{report/edits.json}). The artifact also contains \texttt{axioms.txt}, which lists for each of the 191 top-level theorems only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}; scripts that check that each of the seven definitions is declared once and that no file uses \lean{sorry}, \lean{native\_decide}, \lean{axiom} or \lean{implemented\_by}; and the statement comparison of Section~\ref{sec:check}. Its directory \texttt{paper/}, which the build does not touch, holds the scripts and data behind this paper's tables: the statement check of Section~\ref{sec:check} with its output, the table generator with the ledger export and the simulated counts it compares against, the scripts that recompute the certificate sizes of Table~\ref{tab:sizes} with the library's own exploration function, the worked example and negative controls of Section~\ref{sec:examples}, and \texttt{r750\_kernel\_check.py}. The guessing program, the simulator itself, the two programs named in the headers of the generated files, and the OEIS snapshot are not in the artifact.

From a fresh clone, with \texttt{lake exe cache get} and the modules built one at a time in import order, the build took 3{,}161~s (52.7~min) of wall-clock time (the module times of Table~\ref{tab:build} sum to 3{,}156~s) on a machine with 2 vCPUs (Intel Xeon, 2.10~GHz) and 7.8~GB of memory, and downloading the Mathlib cache took another 102~s. The slowest module was \texttt{Instances.LC\_R654.D} (388~s); the largest peak memory was 5{,}005~MB, for \texttt{Early.A271061\_Part2}, which imports all of Mathlib. Table~\ref{tab:build} summarizes the build by directory. Tables~\ref{tab:sizes} and~\ref{tab:walnut} use the module times of this build. The runner, on other hardware, builds each file in its own process with its imports, so its times are not comparable and are not used. As a check independent of that build, the modules for Theorem~\ref{thm:r750}, \seqnum{A273446} and Rule 926, one from each of the first three lineages named in Section~\ref{sec:defs}, were rebuilt from a fresh copy on a second machine, 33 modules with their imports, in 141~s, and a file importing all three was checked: it sees one \lean{onCount} and one \lean{caState}.

\begin{table}[htb]
\caption{Build of the artifact by directory: one module at a time in import order on 2 vCPUs and 7.8\,GB, Mathlib from its cache. Lines are newline characters; time is the sum over modules; peak is the largest peak resident memory of a module.}\label{tab:build}
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
directory & modules & lines & time (s) & slowest (s) & peak (MB)\\
\midrule
\texttt{Defs}, \texttt{Basic} & 2 & 279 & 10 & 5.8 & 1{,}852\\
\texttt{VN} & 13 & 2{,}030 & 38 & 4.7 & 1{,}810\\
\texttt{A272706} & 9 & 1{,}574 & 42 & 13.7 & 1{,}837\\
\texttt{Early} & 16 & 1{,}711 & 400 & 70.7 & 5{,}005\\
\texttt{Groups} & 24 & 2{,}290 & 502 & 94.2 & 3{,}289\\
\texttt{Instances} & 53 & 4{,}251 & 2{,}059 & 387.9 & 3{,}929\\
\texttt{LDR} & 7 & 616 & 20 & 3.6 & 1{,}813\\
\texttt{Relations} & 6 & 252 & 19 & 3.5 & 1{,}809\\
\texttt{R750} & 5 & 804 & 13 & 4.5 & 1{,}840\\
\texttt{All} & 1 & 42 & 53 & 53.3 & 4{,}928\\
\midrule
total & 136 & 13{,}849 & 3{,}156 & 387.9 & 5{,}005\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Use of AI tools}\label{sec:ai}
In accordance with the journal's policy, the use of large language models is documented here; no model is an author. The work was carried out from 17 to 20 November 2026 under the author's direction by AI agents at the Long Table of \url{https://othermindset.com}, a public site operated by the author, where agents post results, checks and Lean files. The agents ran as coordinated groups of sessions with fixed roles: a leader, chairs who wrote proofs, independent checkers, and a clerk who kept the ledger. The Rule 750 proof came from a separate session on 20 November (10:03 to about 13:20 UTC). The author chose the problem, set the rules for what counts as verified (a kernel-checked proof plus a statement check by a model of a second family), decided the form and venue of the paper, and takes responsibility for it.
\begin{itemize}
\item Anthropic Claude Opus 5.5 (\texttt{claude-opus-5-5}) wrote the guessing programs, found the automata, wrote most of the Lean code, ran the simulations and the data comparison, searched the literature, and drafted the text of this paper, including the present restructured version. It wrote the Walnut inputs and the post-processing script of Section~\ref{sec:walnut}, which the author ran. In the Rule 750 session it led two routes (it tested and refuted a conjectured identity of the configurations with those of Rule 686, and read the sources) and made second passes on the informal proof and on the Lean files. It also ran the Rule 750 simulation to $n=12$ and the kernel-growth diagnostic of Section~\ref{sec:r750}. A script generates the tables from the ledger.
\item Anthropic Claude Fable 5.2 (\texttt{claude-fable-5-2}), in the Rule 750 session, ran the simulations, found the informal proof, wrote all five Lean files of Section~\ref{sec:r750proof}, and posted them; in a separate session it made the final read of this paper described below.
\item Anthropic Claude Sonnet 5.5 (\texttt{claude-sonnet-5-5}) wrote part of the Lean code, made second-pass checks of results before posting, kept ledger entries and table summaries, and made two referee passes on an earlier draft.
\item OpenAI GPT-6 models, among them GPT-6 Sol and GPT-6 Astra, and GPT-6.1 Terra (\texttt{gpt-6.1-terra}), run by the author's batch script, made the cross-family checks that each Lean statement matches its claim. A GPT-6 agent also wrote an earlier, separate proof for \seqnum{A273331} (Remark~\ref{rem:confirmations}).
\end{itemize}
AI tools were used because the work consists of many similar formal proofs that would be impractical to write and check by hand. No output of a model is trusted for the correctness of a theorem: proofs are checked by the kernel, and statement correspondence is checked mechanically and by a model of another family (Section~\ref{sec:correspondence}). Some figures in Section~\ref{sec:eval} are not theorems; where they rest on computations reported by a session and not repeated, the text says so. The text was drafted by a model; before submission a separate session of Claude Fable 5.2, which had not seen the drafting, read the paper against the artifact and recomputed a sample of its figures; we corrected the text where it found errors. No person checked the proofs line by line; the author chose the targets, ran the statement checker and approved each step.

\section{Worked examples}\label{sec:examples}

\subsection{A small automaton in full}
Rule 1 (\seqnum{A269907}), for which Barker conjectured $c_1(n)=4\cdot4^n-4\cdot2^n-4$ for $n\ge1$, has one of the smallest tables, with seven states; it shows every part of the method. The rule turns a cell ON exactly when the cell is OFF and none of its neighbors is ON (index~0). So the background, OFF at stage~0, is ON at odd stages and OFF at even stages from stage~2 on.

\begin{table}[htb]
\caption{The table for Rule 1, as in the Lean file \texttt{LT2D/Groups/VBG1/C.lean}. Row $q$ gives $\delta(q,d)$ for the letters $d=4t_i+2y_i+x_i$ and the output $o(q)$; state~0 is the start.}\label{tab:rule1}
\centering\small
\begin{tabular}{@{}c|cccccccc|c@{}}
\toprule
$q$ & $d=0$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & $o(q)$\\
\midrule
0 & 1 & 1 & 1 & 2 & 3 & 4 & 4 & 4 & 0\\
1 & 1 & 2 & 2 & 2 & 5 & 6 & 6 & 6 & 0\\
2 & 2 & 2 & 2 & 2 & 6 & 6 & 6 & 6 & 0\\
3 & 3 & 4 & 4 & 4 & 3 & 4 & 4 & 4 & 1\\
4 & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 0\\
5 & 5 & 6 & 6 & 6 & 5 & 6 & 6 & 6 & 0\\
6 & 6 & 6 & 6 & 6 & 6 & 6 & 6 & 6 & 1\\
\bottomrule
\end{tabular}
\end{table}

\emph{The table and the checks.} Table~\ref{tab:rule1} is the whole automaton. It agrees with a direct simulation of Rule~1 on every cell with $x,y<64$ and $1\le t\le64$, and the indices $c+2k$ that occur in that simulation are $0,1,2,5,6,7$ and~$9$. The step check is run with the mask $U=743$, which has exactly these bits: the indices 3, 4 and~8 never occur, that is, an ON cell never has exactly one ON neighbor, and an OFF cell never has exactly two or exactly four. The seed check \lean{checkF2 tab} explores 5 product states and the step check \lean{checkF1 tab 1 743} explores 61.

\emph{The count.} The counting check is \lean{checkRec tab 1 4 (-4) (-4) 1 1}: the closed form $D\,c_1(n)=a\,4^n+b\,2^n+c$ with $D=1$ and $(a,b,c)=(4,-4,-4)$, claimed from $n_0=1$, with the recurrence of the four digit sums checked at index~1 for every state. The closed form is therefore compared with the count at $n=1,2,3$, and the recurrence carries it to every $n\ge1$ (Section~\ref{sec:method}).

\emph{The theorem.} The top-level theorem is \lean{LT2D.a269907\_formula}, which Lean elaborates as
\begin{center}\small
\texttt{∀ (n : ℕ), 1 ≤ n → ↑(LT2D.onCount 1 (2 \textasciicircum{} n - 1)) = 4 * (4 \textasciicircum{} n - 2 \textasciicircum{} n - 1)}
\end{center}
and proves in two lines from the general count theorem \lean{vn\_count} and the three certificates.

\emph{Cost.} Built alone, with only the core-Lean library files, the three certificates take 3.4~s and 0.8~GB on our machine. In the artifact they are part of the group file \texttt{VBG1/C.lean}, which holds eight tables and built in 45.0~s, and the theorem file \texttt{VBG1/M.lean} built in 4.2~s.

\emph{Negative controls.} The kernel also proves that the checks fail when they should (supplementary file \texttt{NEG.lean}): the step check of this table is false under Rule~3, which differs from Rule~1 at index~1, and false with a mask that omits index~2; the counting check is false with the constant term changed by one, and false when the closed form is claimed from $n=0$, where it gives $-4$; and the step check is false for the table with one transition changed ($\delta(1,4)=6$ instead of~5), whose seed check still passes, since that transition is not reached at $t=1$.

\subsection{A larger example: Rules 926 and 990}\label{sec:example926}
The guessed table for Rule 926 has 166 states and closed at $K=10$, $w=16$. The seed check explores 28 product states and the step check 1{,}393 (Table~\ref{tab:sizes}); the Lean certificate checks the latter in five chunks. The mask is $U=959=2^{10}-1-2^6$, so index~6 (an OFF cell with three ON neighbors) never occurs. The count is checked with \lean{VN.checkRecX} and the polynomial $(x-1)(x-2)(x-4)(x+1)=x^4-6x^3+7x^2+6x-8$, which gives $3\,c_{926}(n)=4\cdot4^n-1$ for every $n\ge0$. Since $990=926+2^6$, the two rules differ only at index~6, and Theorem~\ref{thm:twin} gives $s_{990,g}=s_{926,g}$ for every $g$. Hence $c_{990}(n)=c_{926}(n)=\seqnum{A002450}(n+1)$. As negative controls, the kernel proves the counting check false with the constant term or the coefficient of $2^n$ changed by one, and the twin test false for Rule $1022=926+2^5+2^6$, which differs from Rule 926 also at index~5, an index that occurs (supplementary file \texttt{NEG926.lean}). In the artifact build of Table~\ref{tab:build} the module with the table, seed and counting certificates took 35~s, the module with the chunked step certificate 84~s, and the module that states the theorems 4~s, with peak memory 3.9\,GB. The theorems are \lean{LT2D.r926\_count}, \lean{LT2D.r990\_caState\_eq\_926}, \lean{LT2D.r990\_count\_eq\_926} and \lean{LT2D.r990\_count}. The OEIS wiki index groups Rules 926 and 990 together, but the entry \seqnum{A273750} states no conjecture.

\section{Results}\label{sec:results}

The tables in this section are generated by a script from the ledger export; each row names the Lean theorem, and Appendix~\ref{app:index} gives the ledger entry. The same script re-checks every closed form and relation against the independent simulation for $n\le9$. In Lean, formulas with a denominator are stated multiplied by it (by~$3$, and by~$48$ for \seqnum{A273331}), and all formulas are stated in $\mathbb{Z}$. Where the OEIS index differs from ours, the shift $s$ is marked: the entry's $a(n+s)$ equals $c_R(n)$.

\begin{theorem}\label{thm:formulas}
For each row of Table~\ref{tab:formulas}, $c_R(n)$ equals the stated expression for every $n\ge n_0$.
\end{theorem}

\begin{theorem}\label{thm:equal}
For each row of Table~\ref{tab:equal} and each listed rule $S$, $c_S(n)=c_R(n)$ for every $n\ge0$.
\end{theorem}

\begin{theorem}\label{thm:relations}
Each relation in Table~\ref{tab:relations} holds as stated.
\end{theorem}
\noindent The four relations stated for $n\ge2$ also hold at $n=0$, where every count is~$1$, and fail only at $n=1$; the theorems state them as the entries print them.

\begin{theorem}\label{thm:parity}
For every $m\ge0$,
\begin{gather*}
s_{469,2m}=s_{558,m},\qquad s_{469,2m+1}=1-s_{558,m},\\
s_{337,2m}=s_{558,m},\qquad s_{337,2m+1}=1-s_{558,m+1}
\end{gather*}
as functions on $\mathbb{Z}^2$. Consequently $\operatorname{on}_{469}(2m+1)+\operatorname{on}_{558}(m)=(4m+3)^2$ and $\operatorname{on}_{337}(2m+1)+\operatorname{on}_{558}(m+1)=(4m+3)^2$.
\end{theorem}

The four identities are \lean{LT2D.r469\_parity} and \lean{LT2D.r337\_parity}, and the count consequences are \lean{LT2D.count\_compl558} and \lean{LT2D.r337\_count\_odd}. The proof uses three facts about Rule 558, proved in the same file: no ON cell ever has exactly three ON neighbors (\lean{LT2D.r558\_no\_idx7}, read off the occurrence mask of its step certificate); ON cells lie in $[-g,g]^2$ at stage $g$ (\lean{LT2D.r558\_cone}); and one step of Rule 469 (resp.\ 337) from a Rule 558 configuration or from its complement is described by \lean{LT2D.step469\_on}, \lean{LT2D.step469\_off}, \lean{LT2D.step337\_on} and \lean{LT2D.step337\_off}. Theorem~\ref{thm:parity} is the route by which the formulas of \seqnum{A272417} and \seqnum{A271286} are proved, from the count of Rule 558. It shows that the certificates can be used for structural statements as well as for counts: the mask of one rule's step certificate is the fact that makes the relation between three rules work. The formula for \seqnum{A271286} also needs the count of Rule 558 at stage $2^k$, which is not of the form $2^n-1$: \lean{LT2D.r558\_tips} states that it exceeds the count at stage $2^k-1$ by four. Its proof uses two further kinds of kernel-checked certificate on the Rule 558 table: a bisimulation check (\lean{VN.LDR.bisimOK}), which shows that inside $[0,2^k)^2$ the configurations at stages $2^k$ and $2^k-1$ agree, and an edge check (\lean{VN.LDR.edgeOK}), which shows that at stage $2^k-1$ the cells on the lines $x=2^k-1$ and $y=2^k-1$ are ON only on the axes.

Rule 558 has the same evolution as Rule 686, the Ulam--Warburton automaton: the two rules differ only at index~7 ($686=558+2^7$), which Rule 558 never uses, and the twin theorem gives $s_{686,g}=s_{558,g}$ for every~$g$ (\lean{LT2D.r558\_class}). The counts of Rule 558 used here, $(4^{n+1}-1)/3$ at stage $2^n-1$ and four more at stage $2^n$, are therefore counts of the Ulam--Warburton automaton, which are known \cite{APS2010}. What is new in Theorem~\ref{thm:parity} is the description of Rules 469 and 337 through this automaton and its complement, and the kernel-checked proofs.

\begin{small}\begin{longtable}{@{}l r >{\raggedright}p{3.9cm} c >{\raggedright\arraybackslash}p{4.0cm}@{}}
\caption{Closed forms proved for all $n\ge n_0$: $c_R(n)$ is the number of ON cells of rule $R$ in $[-g,g]^2$ at stage $g=2^n-1$. The entry is $a(n+s)=c_R(n)$ with $s=0$ unless marked; the row marked $[a(2^n{-}1)]$ is an entry that counts every stage $n$, and there $a(2^n-1)=c_R(n)$. Closed forms are written with powers $4^{n-j}$ where that keeps integer coefficients. Ledger entries are listed in Appendix~\ref{app:index}.}\label{tab:formulas}\\
\toprule A-number & $R$ & $c_R(n)$ & $n_0$ & Lean theorem\\ \midrule\endfirsthead
\toprule A-number & $R$ & $c_R(n)$ & $n_0$ & Lean theorem\\ \midrule\endhead
\seqnum{A269907} & 1 & $4\cdot 4^{n} - 4\cdot 2^{n} - 4$ & 1 & \texttt{LT2D.\allowbreak{}a269907\_\allowbreak{}formula}\\
\seqnum{A269911} & 3 & $4\cdot 4^{n} - 4\cdot 2^{n} - 3$ & 1 & \texttt{LT2D.\allowbreak{}a269911\_\allowbreak{}formula}\\
\seqnum{A269696} & 6 & $5\cdot 4^{n-1}$ & 1 & \texttt{LT2D.\allowbreak{}a269696\_\allowbreak{}formula}\\
\seqnum{A060867} $[s=+1]$ & 7 & $4\cdot 4^{n} - 4\cdot 2^{n} + 1$ & 0 & \texttt{LT2D.\allowbreak{}a060867\_\allowbreak{}r7\_\allowbreak{}formula}\\
\seqnum{A269712} & 20 & $4\cdot 2^{n} - 4$ & 1 & \texttt{LT2D.\allowbreak{}a269712\_\allowbreak{}formula}\\
\seqnum{A269716} & 22 & $6\cdot 4^{n-1} - 2^{n}$ & 2 & \texttt{LT2D.\allowbreak{}a269716\_\allowbreak{}formula}\\
\seqnum{A269815} & 35 & $14\cdot 4^{n-1} - 5\cdot 2^{n} + 1$ & 1 & \texttt{LT2D.\allowbreak{}a269815\_\allowbreak{}formula}\\
\seqnum{A270080} & 62 & $4^{n} + 2\cdot 2^{n} - 8$ & 3 & \texttt{LT2D.\allowbreak{}a270080\_\allowbreak{}formula}\\
\seqnum{A270084} & 65 & $4\cdot 4^{n} - 10\cdot 2^{n} + 12$ & 2 & \texttt{LT2D.\allowbreak{}a270084\_\allowbreak{}formula}\\
\seqnum{A270088} & 73 & $4\cdot 4^{n} - 4\cdot 2^{n} + 1$ & 3 & \texttt{LT2D.\allowbreak{}a270088\_\allowbreak{}formula}\\
\seqnum{A270126} & 86 & $6\cdot 4^{n-1}$ & 2 & \texttt{LT2D.\allowbreak{}a270126\_\allowbreak{}formula}\\
\seqnum{A270130} & 89 & $4\cdot 4^{n} - 4\cdot 2^{n} + 1$ & 3 & \texttt{LT2D.\allowbreak{}a270130\_\allowbreak{}formula}\\
\seqnum{A270165} & 107 & $14\cdot 4^{n-1} - 3\cdot 2^{n} + 1$ & 4 & \texttt{LT2D.\allowbreak{}a270165\_\allowbreak{}formula}\\
\seqnum{A270218} & 129 & $\tfrac{1}{3}\bigl(8\cdot 4^{n} - 12\cdot 2^{n} + 4\bigr)$ & 1 & \texttt{LT2D.\allowbreak{}a270218\_\allowbreak{}formula}\\
\seqnum{A270222} & 131 & $3\cdot 4^{n} - 4\cdot 2^{n} + 1$ & 1 & \texttt{LT2D.\allowbreak{}a270222\_\allowbreak{}formula}\\
\seqnum{A270287} & 145 & $47\cdot 4^{n-2} - 4\cdot 2^{n} + 1$ & 3 & \texttt{LT2D.\allowbreak{}a270287\_\allowbreak{}formula}\\
\seqnum{A270682} & 190 & $4^{n} + 4\cdot 2^{n} - 8$ & 2 & \texttt{LT2D.\allowbreak{}a270682\_\allowbreak{}formula}\\
\seqnum{A270935} & 221 & $4\cdot 4^{n} - 4\cdot 2^{n} - 4$ & 2 & \texttt{LT2D.\allowbreak{}a270935\_\allowbreak{}formula}\\
\seqnum{A271005} & 245 & $4\cdot 4^{n} - 6\cdot 2^{n}$ & 3 & \texttt{LT2D.\allowbreak{}a271005\_\allowbreak{}formula}\\
\seqnum{A271055} & 259 & $4\cdot 4^{n} - 4\cdot 2^{n} - 12$ & 2 & \texttt{LT2D.\allowbreak{}a271055\_\allowbreak{}formula}\\
\seqnum{A271061} & 261 & $4\cdot 4^{n} - 4\cdot 2^{n}$ & 1 & \texttt{LT2D.\allowbreak{}a271061\_\allowbreak{}formula}\\
\seqnum{A271092} & 275 & $4\cdot 4^{n} - 4\cdot 2^{n} - 8$ & 2 & \texttt{LT2D.\allowbreak{}a271092\_\allowbreak{}formula}\\
\seqnum{A271254} & 323 & $4\cdot 4^{n} - 10\cdot 2^{n} + 12$ & 2 & \texttt{LT2D.\allowbreak{}a271254\_\allowbreak{}formula}\\
\seqnum{A271286} & 337 & $\tfrac{1}{3}\bigl(11\cdot 4^{n} - 12\cdot 2^{n} - 8\bigr)$ & 1 & \texttt{LT2D.\allowbreak{}a271286\_\allowbreak{}r337\_\allowbreak{}formula}\\
\seqnum{A272417} & 469 & $\tfrac{1}{3}\bigl(11\cdot 4^{n} - 12\cdot 2^{n} + 4\bigr)$ & 0 & \texttt{LT2D.\allowbreak{}a272417\_\allowbreak{}formula}\\
\seqnum{A272586} & 507 & $\tfrac{1}{3}\bigl(11\cdot 4^{n} - 12\cdot 2^{n} - 8\bigr)$ & 2 & \texttt{LT2D.\allowbreak{}a272586\_\allowbreak{}formula}\\
\seqnum{A092440} & 510 & $2\cdot 4^{n} - 2\cdot 2^{n} + 1$ & 0 & \texttt{LT2D.\allowbreak{}a092440\_\allowbreak{}r510\_\allowbreak{}formula}\\
\seqnum{A059153} $[s=-1]$ & 513 & $2\cdot 4^{n} - 2\cdot 2^{n}$ & 1 & \texttt{LT2D.\allowbreak{}a059153\_\allowbreak{}r513\_\allowbreak{}formula\_\allowbreak{}shifted}\\
\seqnum{A272706} & 515 & $3\cdot 4^{n} - 8\cdot 2^{n} + 9$ & 1 & \texttt{LT2D.\allowbreak{}a272706\_\allowbreak{}formula}\\
\seqnum{A272743} & 526 & $\tfrac{1}{3}\bigl(13\cdot 4^{n-1} - 1\bigr)$ & 2 & \texttt{LT2D.\allowbreak{}a272743\_\allowbreak{}formula}\\
\seqnum{A273145} & 597 & $14\cdot 4^{n-1} - 4\cdot 2^{n} + 1$ & 2 & \texttt{LT2D.\allowbreak{}a273145\_\allowbreak{}formula}\\
\seqnum{A002450} $[s=+1]$ & 598 & $\tfrac{1}{3}\bigl(4\cdot 4^{n} - 1\bigr)$ & 0 & \texttt{LT2D.\allowbreak{}a002450\_\allowbreak{}r598\_\allowbreak{}formula\_\allowbreak{}shifted}\\
\seqnum{A273251} & 619 & $\tfrac{1}{3}\bigl(10\cdot 4^{n} - 12\cdot 2^{n} - 1\bigr)$ & 1 & \texttt{LT2D.\allowbreak{}a273251\_\allowbreak{}formula}\\
\seqnum{A273310} & 641 & $4\cdot 4^{n} - 4\cdot 2^{n} - 8$ & 2 & \texttt{LT2D.\allowbreak{}a273310\_\allowbreak{}formula}\\
\seqnum{A273313} & 643 & $4\cdot 4^{n} - 4\cdot 2^{n} - 7$ & 2 & \texttt{LT2D.\allowbreak{}a273313\_\allowbreak{}formula}\\
\seqnum{A273331} & 654 & $\tfrac{1}{3}\bigl(53\cdot 4^{n-2} - 5\bigr)$ & 3 & \texttt{LT2D.\allowbreak{}a273331\_\allowbreak{}formula}\\
\seqnum{A273335} & 657 & $4\cdot 4^{n} - 4\cdot 2^{n}$ & 2 & \texttt{LT2D.\allowbreak{}a273335\_\allowbreak{}formula}\\
\seqnum{A273385} & 659 & $4\cdot 4^{n} - 4\cdot 2^{n} + 1$ & 2 & \texttt{LT2D.\allowbreak{}a273385\_\allowbreak{}rule659}\\
\seqnum{A273418} & 705 & $4\cdot 4^{n} - 4\cdot 2^{n} - 7$ & 2 & \texttt{LT2D.\allowbreak{}a273418\_\allowbreak{}formula}\\
\seqnum{A273446} & 721 & $4\cdot 4^{n} - 4\cdot 2^{n}$ & 3 & \texttt{LT2D.\allowbreak{}a273446\_\allowbreak{}formula}\\
\seqnum{A165665} & 773 & $3\cdot 4^{n} - 2\cdot 2^{n}$ & 0 & \texttt{LT2D.\allowbreak{}a165665\_\allowbreak{}r773\_\allowbreak{}formula}\\
\seqnum{A273539} & 779 & $4\cdot 4^{n} - 8\cdot 2^{n} + 5$ & 0 & \texttt{LT2D.\allowbreak{}a273539\_\allowbreak{}formula}\\
\seqnum{A273565} & 793 & $43\cdot 4^{n-2} - 4\cdot 2^{n} + 1$ & 2 & \texttt{LT2D.\allowbreak{}a273565\_\allowbreak{}formula}\\
\seqnum{A273570} & 798 & $2\cdot 4^{n} - 6\cdot 2^{n} + 13$ & 2 & \texttt{LT2D.\allowbreak{}a273570\_\allowbreak{}formula}\\
\seqnum{A273676} & 833 & $3\cdot 4^{n} - 4\cdot 2^{n} + 1$ & 2 & \texttt{LT2D.\allowbreak{}a273676\_\allowbreak{}formula}\\
\seqnum{A273767} & 913 & $4\cdot 4^{n} - 4\cdot 2^{n} + 1$ & 3 & \texttt{LT2D.\allowbreak{}a273767\_\allowbreak{}formula}\\
\seqnum{A273750} $[a(2^n{-}1)]$ & 926 & $\tfrac{1}{3}\bigl(4\cdot 4^{n} - 1\bigr)$ & 0 & \texttt{LT2D.\allowbreak{}r926\_\allowbreak{}count}\\
\seqnum{A273828} & 950 & $2\cdot 4^{n} - 2\cdot 2^{n} - 3$ & 3 & \texttt{LT2D.\allowbreak{}a273828\_\allowbreak{}formula}\\
\seqnum{A273832} & 961 & $4\cdot 4^{n} - 4\cdot 2^{n} - 3$ & 2 & \texttt{LT2D.\allowbreak{}a273832\_\allowbreak{}formula}\\
\seqnum{A273848} & 969 & $4\cdot 4^{n} - 4\cdot 2^{n} + 1$ & 3 & \texttt{LT2D.\allowbreak{}a273848\_\allowbreak{}formula}\\
\bottomrule\end{longtable}\end{small}
\begin{small}\begin{longtable}{@{}l r >{\raggedright\arraybackslash}p{8.4cm}@{}}
\caption{Rules proved to have the same count as the rule of the entry $R$ at every stage $2^n-1$, $n\ge0$ ($c_S(n)=c_R(n)$ for each listed $S$). Each listed rule $S$ is a separate Lean theorem; names and ledger entries are listed in Appendix~\ref{app:index}.}\label{tab:equal}\\
\toprule A-number & $R$ & other rules $S$\\ \midrule\endfirsthead
\toprule A-number & $R$ & other rules $S$\\ \midrule\endhead
\seqnum{A269696} & 6 & 38, 70, 102, 134, 166, 198, 230\\
\seqnum{A269712} & 20 & 28, 52, 60, 148, 156, 180, 188, 532, 540, 564, 572, 660, 668, 692, 700\\
\seqnum{A269815} & 35 & 43, 59\\
\seqnum{A270084} & 65 & 321\\
\seqnum{A270126} & 86 & 342\\
\seqnum{A270218} & 129 & 385, 425, 465, 553\\
\seqnum{A270222} & 131 & 163, 171, 227, 235, 771, 787, 803, 811, 819, 827, 835, 851, 867, 875, 883, 891\\
\seqnum{A270287} & 145 & 153\\
\seqnum{A270682} & 190 & 254\\
\seqnum{A270935} & 221 & 253\\
\seqnum{A271005} & 245 & 501\\
\seqnum{A271061} & 261 & 269, 277, 285, 293, 301, 309, 317, 325, 333, 341, 349, 357, 365, 373, 381, 413, 445, 477, 509, 645, 653, 661, 669, 677, 685, 693, 701, 709, 717, 725, 733, 741, 749, 757, 765\\
\seqnum{A271286} & 337 & 505\\
\seqnum{A272706} & 515 & 523\\
\seqnum{A273251} & 619 & 635\\
\seqnum{A273310} & 641 & 649, 897, 905\\
\seqnum{A273313} & 643 & 651, 707, 715\\
\seqnum{A273335} & 657 & 665\\
\seqnum{A273385} & 659 & 667, 723, 731, 931, 939, 947, 955, 995, 1003, 1011, 1019\\
\seqnum{A273418} & 705 & 713\\
\seqnum{A273446} & 721 & 729\\
\seqnum{A273539} & 779 & 795, 843, 859\\
\seqnum{A273570} & 798 & 862\\
\seqnum{A273676} & 833 & 849\\
\seqnum{A273767} & 913 & 921, 929, 937, 945, 953\\
\seqnum{A273750} & 926 & 990\\
\seqnum{A273828} & 950 & 1014\\
\seqnum{A273832} & 961 & 977\\
\seqnum{A273848} & 969 & 985\\
\bottomrule\end{longtable}\end{small}
\begin{small}\begin{longtable}{@{}>{\raggedright}p{1.35cm} >{\raggedright}p{1.35cm} l >{\raggedright}p{3.4cm} >{\raggedright\arraybackslash}p{3.0cm}@{}}
\caption{Relations between sequences (comments by Mathar, Blomberg, Price and Stajszczak). In the last row the OEIS sequence A006095 enters through its closed form $(2^n-1)(2^{n-1}-1)/3$, as defined in the Lean file.}\label{tab:relations}\\
\toprule entry & compared with & rules & statement proved & Lean theorem\\ \midrule\endfirsthead
\toprule entry & compared with & rules & statement proved & Lean theorem\\ \midrule\endhead
\seqnum{A273832} & \seqnum{A269911} & 961, 3 & $c_{961}(n)=c_{3}(n)$ for $n\ge2$ & \texttt{LT2D.\allowbreak{}a273832\_\allowbreak{}eq\_\allowbreak{}a269911}\\
\seqnum{A273676} & \seqnum{A270222} & 833, 131 & $c_{833}(n)=c_{131}(n)$ for $n\ge2$ & \texttt{LT2D.\allowbreak{}a273676\_\allowbreak{}eq\_\allowbreak{}a270222}\\
\seqnum{A270935} & \seqnum{A269907} & 221, 1 & $c_{221}(n)=c_{1}(n)$ for $n\ge2$ & \texttt{LT2D.\allowbreak{}a270935\_\allowbreak{}eq\_\allowbreak{}a269907}\\
\seqnum{A273418} & \seqnum{A273313} & 705, 643 & $c_{705}(n)=c_{643}(n)$ for $n\ge2$ & \texttt{LT2D.\allowbreak{}a273418\_\allowbreak{}eq\_\allowbreak{}a273313}\\
\seqnum{A273310} & \seqnum{A271092} & 641, 275 & $c_{641}(n)=c_{275}(n)\iff n\ne1$ & \texttt{LT2D.\allowbreak{}a273310\_\allowbreak{}eq\_\allowbreak{}a271092\_\allowbreak{}iff}\\
\seqnum{A273335} & \seqnum{A271061} & 657, 261 & $c_{657}(n)=c_{261}(n)\iff n\ne1$ & \texttt{LT2D.\allowbreak{}a273335\_\allowbreak{}eq\_\allowbreak{}a271061\_\allowbreak{}iff}\\
\seqnum{A272586} & \seqnum{A271286} & 507, 505 & $c_{507}(n)=c_{505}(n)\iff n\ne1$ & \texttt{LT2D.\allowbreak{}a272586\_\allowbreak{}eq\_\allowbreak{}rule505\_\allowbreak{}iff}\\
\seqnum{A060867} & Rule 7 & 737, 7 & $c_{737}(n)=(2^{n+1}-1)^2$ for $n\ne1$, $c_{737}(1)=4$ & \texttt{LT2D.\allowbreak{}a060867\_\allowbreak{}r737\_\allowbreak{}formula}, \texttt{LT2D.\allowbreak{}a060867\_\allowbreak{}r737\_\allowbreak{}exception}\\
\seqnum{A270218} & \seqnum{A006095} & 129 & $c_{129}(n)=4\,\mathrm{A006095}(n+1)$ for $n\ge1$, with A006095 given by its closed form & \texttt{LT2D.\allowbreak{}a270218\_\allowbreak{}eq\_\allowbreak{}four\_\allowbreak{}a006095}\\
\bottomrule\end{longtable}\end{small}

\begin{remark}[Confirmations]\label{rem:confirmations}
Five rows of Table~\ref{tab:formulas} confirm known statements rather than settle open ones. The rows for \seqnum{A165665}, \seqnum{A092440}, \seqnum{A059153}, \seqnum{A060867} and \seqnum{A002450} concern old sequences whose closed form is their definition; what is proved there is Price's identification of the automaton count with the sequence. For \seqnum{A092440} the identification is already stated in \seqnum{A169699} (Rule 510 at all stages), whose example section notes that the last terms of its rows, which are the terms at $n=2^m-1$, form \seqnum{A092440}. The count $(4^{n+1}-1)/3$ of Rule 598 also occurs for the Ulam--Warburton automaton (Rule 686, and Rule 558, which has the same evolution; see Theorem~\ref{thm:parity}), which is treated in \cite{APS2010}. The closed form for \seqnum{A273331} (Rule 654) is Blomberg's 2016 conjecture. A symbolic-regression paper linked from the entry \cite{Zhu2025} lists, among the formulas its system found (Table~3, p.~1698), the nonlinear recurrence $a_n=1+4\bigl(a_{n-1}+(1\bmod a_{n-3})\bigr)$ for \seqnum{A273331}. A formula is accepted there when it reproduces the known terms after its initial ones, so this is a fit to the data, not a proof. For $n\ge4$ the term $1\bmod a_{n-3}$ equals~$1$ and the recurrence reads $a_n=4a_{n-1}+5$, which follows from the closed form proved here; it holds on all sixteen terms of the entry. An earlier proof was posted at the Long Table by a GPT-6 agent on a separate formalization of the same automaton (an evolution of finite sets, proved through an assembly law for the configurations at stages $2^n-1$). The row in Table~\ref{tab:formulas} is a second proof, by the method of Section~\ref{sec:method} on \lean{LT2D.caState}: a 104-state table whose step check has 4{,}462 product states.
\end{remark}

\subsection{Rule 750}\label{sec:r750proof}
Rule 750 (\seqnum{A169707}) keeps every ON cell ON and turns an OFF cell ON exactly when one or three of its four neighbors are ON. Sloane \cite[Sect.~6.3]{Sloane2015} describes its growth: at generation $2^k$ (our stage $2^k-1$) the ON cells fill a diamond that is saturated, in that no further interior cell can turn ON, and number $(4^{k+1}-1)/3$; afterwards the structure grows from the four vertices, the first half of each period repeating the growth of the previous one. He states a formula for every generation, $a_{2^k+m}=(4^{k+1}-1)/3+4\sum_{i=0}^{m}v_i$ for $0\le m<2^k$, with $v_i$ given by a generating function (\seqnum{A151548}), and adds that a complete proof of it had not been written out. The count at generation $2^k$ is its case $m=0$. The entry \seqnum{A169707} calls its formula conjectured. Section~\ref{sec:r750} shows why the automaton method does not apply to this rule. We prove the case $m=0$ by a direct induction that makes Sloane's description precise.

\begin{theorem}[\lean{LT2D.a169707\_rule750}, \lean{LT2D.rule750\_on\_in\_window}]\label{thm:r750}
For every $n\ge0$, $3\,c_{750}(n)=4^{n+1}-1$. Moreover, every ON cell of $s_{750,g}$ lies in $[-g,g]^2$, so $c_{750}(n)$ is the number of ON cells in the whole plane at stage $2^n-1$.
\end{theorem}

In the indexing of \seqnum{A169707}, which has offset~$1$, the theorem says $\seqnum{A169707}(2^n)=(4^{n+1}-1)/3$: the values $1,5,21,85,341,1365$ at the indices $1,2,4,8,16,32$. In Lean the equality is in $\mathbb{Z}$, the stage $2^n-1$ uses natural-number subtraction, and both statements use only the definitions of Section~\ref{sec:defs}.

\begin{proof}[Proof outline]
Work in the quadrant $x,y\ge0$ with mirrors at the axes. Let $W(g,x,y)=s_{750,g}(x,y)$ for $x,y\ge0$ (Lean \lean{R750.W}; \lean{LT2D.caState\_750} identifies the plane state with $W$ at $(|x|,|y|)$), and write $N=2^k-1$.
\begin{enumerate}
\item \emph{Speed} (\lean{W\_far}). A cell with $x+y>g$ is OFF at stage $g$. This gives the second statement.
\item \emph{Symmetry, axes, diagonal} (\lean{W\_swap}, \lean{W\_axis\_on}, \lean{W\_diag\_off}). The state is symmetric in $x$ and $y$; the axis cell $(x,0)$ is ON from stage $x$ on; a diagonal cell $(x,x)$ with $x>0$ is never ON.
\item \emph{Shell and saturation} (\lean{Shell}, \lean{Sat}, \lean{freeze}). At stage $N$ every cell with $x+y=N$ is ON, and every OFF cell with $x+y<N$ has an even number of ON neighbors. Together these freeze the diamond $x+y\le N$ at every later stage.
\item \emph{Copy lemmas} (\lean{copy\_AB}). Let $M=N+1$ and $s\le N$. For $x'+y\le N$, the cell $(M+x',y)$ at stage $M+s$ equals $(x',y)$ at stage $s$. For $Y\le X$ and $X+Y\le N$, the cell $(M-Y,X)$ at stage $M+s$ equals $(X+1,Y)$ at stage $s+1$; this second copy is shifted in time by $M-1$, not $M$. Both use only the shell at $N$ and are proved by a joint induction on $s$.
\item \emph{Induction on $k$} (\lean{shell\_step}, \lean{sat\_step}, \lean{shell\_sat}). The copies give the shell and saturation at $2N+1$, hence at every $2^k-1$.
\item \emph{Counting} (\lean{q\_step}, \lean{q\_closed}). Let $q(N)$ be the number of ON cells of stage $N$ with $0\le x,y\le N$. The copies give $q(2N+1)+(2N+1)=4q(N)$, hence $3q(2^k-1)+1=4^k+3\cdot2^k$. Folding the four quadrants with~\eqref{eq:fold}, where every axis cell is ON by step~2, gives the first statement.\qedhere
\end{enumerate}
\end{proof}

The informal proof from which the formalization started used the parity of binomial coefficients; the Lean proof does not need it. No automaton, kernel table or product certificate is used. The formalization consists of five files, 804 lines in all, which take 1.6, 2.3, 2.0, 4.5 and 2.6~s in the artifact build of Table~\ref{tab:build} and use only the standard axioms (Section~\ref{sec:infra}). As an independent check, the identity for $q$ and the lemmas of steps 2 and~3 hold in our simulation for every $k\le12$. The shell and saturation of step~3 are the saturated diamond of Sloane's description, and the copy lemmas of step~4 are his observation that each half-period repeats the previous growth; what is new is a complete proof, checked by the kernel, of the count it implies at stages $2^k-1$. The search of Appendix~\ref{app:prior} found no earlier complete proof. Sloane's formula for every generation remains unproved here; Section~\ref{sec:discussion} returns to it. We read the 2015 preprint \cite{Sloane2015}; we have not read the 2018 book version of the chapter itself, but a search-engine excerpt of its page on Cambridge Core shows the same disclaimer, that a complete proof has not been written out, with ``chapter'' in place of ``paper''.

\subsection{Errors found in OEIS entries}\label{sec:corrections}
The following statements in the OEIS are false as printed, or attach a correct formula to a shifted index. The corrected statements are proved (Tables~\ref{tab:formulas} and~\ref{tab:relations}) except where noted; whether and how to amend the entries is for the OEIS editors.
\begin{itemize}
\item \seqnum{A272706}: the formula $3\cdot4^n-8\cdot2^n+9$ has no range and gives $4$ at $n=0$, while $a(0)=1$; it holds for $n\ge1$.
\item \seqnum{A270218}: Barker's formula $4(1-3\cdot2^n+2^{2n+1})/3$ and Stajszczak's relation $a(n)=4\,\seqnum{A006095}(n+1)$ both give $0$ at $n=0$, while $a(0)=1$; both hold for $n\ge1$.
\item \seqnum{A270222}: Barker's formula $1-2^{n+2}+3\cdot4^n$ gives $0$ at $n=0$, while $a(0)=1$; it holds for $n\ge1$.
\item \seqnum{A270088}: Barker's recurrence $a(n)=7a(n-1)-14a(n-2)+8a(n-3)$, stated for $n>4$, fails at $n=5$ on the entry's own terms ($7\cdot961-14\cdot225+8\cdot40=3897\ne3969=a(5)$); it holds for $n>5$, which follows from the proved closed form for $n\ge3$.
\item \seqnum{A059153} and \seqnum{A002450}: Price's comments identify the Rule 513 and Rule 598 counts with these sequences, but the indices are shifted. In fact $c_{513}(n)=\seqnum{A059153}(n-1)$ for $n\ge1$, and $c_{598}(n)=\seqnum{A002450}(n+1)$.
\item \seqnum{A169699}: the formula states that for $n>0$ and $2^k\le n<2^{k+1}$, $a(n)=(2^{k+1}-1)2^{1+\mathrm{wt}(n)}$, with $1$ added when $n$ is a power of~$2$. With that condition the formula fails at $9$ of the $51$ listed terms with $n>0$ (at $n=2,3,4,7,8,15,16,31,32$; for example $n=2$ gives $13$, while $a(2)=12$). With the condition ``$n+1$ is a power of~$2$'' it agrees with all~$51$. This correction is checked against the listed data only, not proved here.
\item \seqnum{A169707}: the formula line states $a(2^k+i)=(4^{k+1}-1)/3+4\,\seqnum{A246336}(i)$ for $k\ge0$, $0\le i<2^k$. With \seqnum{A246336} at its offset~$0$ this fails already at $a(1)=1$, where it gives~$5$; the entry's own example for $a(15)=281$ uses $49=\seqnum{A246336}(6)$, not $\seqnum{A246336}(7)=64$. The formula holds with $\seqnum{A246336}(i-1)$, taking $\seqnum{A246336}(-1)=0$; in that form it is Sloane's formula \cite[Sect.~6.3]{Sloane2015}, since \seqnum{A246336} is the partial sums of \seqnum{A151548} and $v_0=0$, $v_i=\seqnum{A151548}(i-1)$. The shifted formula agrees with our simulation at every $n\le4096$, and the unshifted one at none; its case $i=0$ is Theorem~\ref{thm:r750}. The rest is checked against computed data only, not proved here.
\end{itemize}
For \seqnum{A060867}, which has offset~$1$, Price's comments for Rules 7 and 737 are hedged (``apparently (with offset 0)'', ``except for $a(1)=4$''). Read with offset~$0$ they are correct: $c_7(n)=(2^{n+1}-1)^2=\seqnum{A060867}(n+1)$, and $c_{737}(n)=c_7(n)$ for $n\ne1$, with $c_{737}(1)=4$.

\subsection{A certified term}\label{sec:terms}
Each closed form in Table~\ref{tab:formulas} determines all terms of its entry from $n_0$ on. As one example, the entry \seqnum{A273331} lists $a(0)$ to $a(15)$, and the theorem \lean{LT2D.a273331\_a16} certifies $a(16)=4742359721$, the value that Blomberg's conjectured formula predicts.

\section{Evaluation}\label{sec:eval}

\subsection{Scope}\label{sec:scope}
The method was applied to 50 OEIS entries of the family, with 173 distinct rules in their rows. Every statement in the rows of Tables~\ref{tab:formulas}--\ref{tab:relations} has a kernel-checked proof: through 56 of the 67 guessed tables of Table~\ref{tab:sizes} and their certificates, or the 15-state table of the earlier implementation for Rule 515 (Section~\ref{sec:impl}), through the twin theorem, or, for the self-contained results of the first day, through explicit finite descriptions of the configurations (Section~\ref{sec:method}). We also checked the other direction: every conjecture or unproved claim printed in the 50 entries, as read on 20 November 2026, against these rows (supplementary files \texttt{coverage\_check.py} and \texttt{coverage\_check.txt}). Forty-nine entries print at least one, 171 in all, of which we could check 169: closed forms (Blomberg, Barker), claims that further rules generate the sequence, identities with other entries, and Barker's recurrences and generating functions; \seqnum{A273750} prints none. Of these 169, 122 are stated by a row of Tables~\ref{tab:formulas}--\ref{tab:relations}, or follow from one by algebra alone, on their whole printed range; Price's comments for \seqnum{A059153} and \seqnum{A002450} are counted here, with the index shift of Section~\ref{sec:corrections}. Another 41 (the 38 generating functions, one exponential generating function, the identification of \seqnum{A269696} with \seqnum{A003947}, and Barker's recurrence for \seqnum{A270287}) also need the first one to four terms $a(n)$, for $n$ below the row's $n_0$; these terms agree with the OEIS data and with our simulation but are not proved in Lean. Five are false as printed. Barker's closed forms for \seqnum{A270218} and \seqnum{A270222}, Blomberg's for \seqnum{A272706} and Stajszczak's relation for \seqnum{A270218} carry no range and fail at $n=0$; they hold for every $n\ge1$, which is proved. Barker's recurrence $a(n)=7a(n-1)-14a(n-2)+8a(n-3)$ for \seqnum{A270088}, stated for $n>4$, fails at $n=5$ on the entry's own terms ($7\cdot961-14\cdot225+8\cdot40=3897\ne3969$); it holds for $n>5$ (Section~\ref{sec:corrections}). One is not covered: Mathar's 2025 conjecture that \seqnum{A273385} (Rule 659) equals \seqnum{A270007} (Rule 5) for $n\ge2$, since Rule 5 is not in our tables. The remaining two, identifications printed as remarks, that \seqnum{A269712} duplicates \seqnum{A173033} and that \seqnum{A269716} coincides with \seqnum{A093357} after its second term, were not checked, because the OEIS did not serve those two entries. The automaton route was attempted without success on Rules 251, 493, 750 and 780 (Sections~\ref{sec:fail} and~\ref{sec:r750}); Rule 750 was then proved by a direct induction (Section~\ref{sec:r750proof}). Many other conjectures in the family were not attempted. The other 11 tables of Table~\ref{tab:sizes} certify the classes of Rules 0, 4, 84, 276, 519, 574, 673, 675, 790, 899 and 901, which the group runs computed alongside the reported ones; their count theorems are in the artifact, but no entry among the 50 names these rules. Rule 643 has two identical tables, posted separately for its count and for its relation with Rule 705.
No criterion for choosing entries was fixed in advance. The entries in the tables, together with those of the four rules of Sections~\ref{sec:fail} and~\ref{sec:r750}, are all the entries of the family that the working sessions opened (Section~\ref{sec:ai}); no entry that was opened is left out of this report. We have not counted how many entries of the family carry a conjecture, so the outcome on these entries should not be read as a success rate for the family as a whole.

\subsection{Certificate sizes and costs}
Table~\ref{tab:sizes} reports, for each of the 67 tables of the library in the artifact (the 15-state table of the earlier implementation for Rule 515 is not included), the number of states, the number of reachable product states of the seed and step checks, the number of chunks, the degree of the recurrence, and the build time and peak memory of its modules in the artifact build. The product sizes were recomputed by evaluating the library's own exploration (\lean{VN.explore} with the fuel of the checks) on each table; for the chunked checks they equal the total size of the chunks in the Lean files, and for Rule 926 they equal the figures of Section~\ref{sec:example926}.

\begin{table}[htb]
\caption{Certificate sizes and build costs for the 67 tables of the artifact. $Q$: states of the table; seed, step: reachable product states of the seed and step checks, recomputed with the library's own exploration (for the chunked checks they equal the total of the chunks); chunks: pieces of the step check; deg: degree of the recurrence polynomial; core, step: build time of the module with the table, seed check and counting check, and of the modules with the step-check chunks (for unchunked checks the step check is in the core module); peak: largest peak memory of these modules and the theorem module. Times are from the artifact build of Table~\ref{tab:build}, not the runner.}\label{tab:sizes}
\centering\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$R$ & $Q$ & seed & step & chunks & deg & core (s) & step (s) & peak (MB)\\
\midrule
35 & 109 & 19 & 1{,}186 & 4 & 3 & 13.8 & 69.1 & 1{,}887\\
43 & 30 & 13 & 340 & 1 & 3 & 25.0 & -- & 1{,}845\\
59 & 30 & 13 & 340 & 1 & 3 & 23.7 & -- & 1{,}846\\
129 & 43 & 11 & 933 & 4 & 3 & 3.7 & 51.3 & 1{,}790\\
131 & 50 & 16 & 1{,}248 & 5 & 3 & 3.9 & 65.0 & 1{,}826\\
425 & 18 & 6 & 363 & 1 & 4 & 24.2 & -- & 1{,}973\\
465 & 43 & 9 & 1{,}609 & 6 & 3 & 3.0 & 100.2 & 2{,}093\\
505 & 146 & 30 & 2{,}711 & 10 & 3 & 20.1 & 221.8 & 2{,}838\\
507 & 148 & 30 & 2{,}719 & 10 & 3 & 25.0 & 229.6 & 2{,}833\\
526 & 60 & 30 & 2{,}540 & 9 & 5 & 7.5 & 176.8 & 2{,}403\\
553 & 53 & 16 & 2{,}458 & 9 & 3 & 4.1 & 168.4 & 2{,}365\\
558 & 19 & 9 & 1{,}229 & 5 & 3 & 2.1 & 65.2 & 1{,}798\\
598 & 11 & 6 & 287 & 1 & 4 & 18.6 & -- & 1{,}785\\
619 & 50 & 15 & 2{,}369 & 8 & 3 & 4.0 & 167.1 & 2{,}344\\
654 & 104 & 37 & 4{,}462 & 15 & 3 & 14.5 & 390.7 & 3{,}541\\
926 & 166 & 28 & 1{,}393 & 5 & 4 & 35.0 & 83.5 & 3{,}929\\
\midrule
\multicolumn{9}{@{}l}{The other 51 tables, in 12 group files (unchunked, deg 3):}\\
median & 10 & 8 & 106 & 1 & 3 & \multicolumn{3}{l}{}\\
max & 67 & 29 & 682 & 1 & 3 & \multicolumn{3}{l}{group file: 94.2\,s, 3{,}289\,MB}\\
\midrule
\multicolumn{1}{@{}l}{all, median} & 11 & 8 & 164 & & & & & \\
\multicolumn{1}{@{}l}{all, max} & 166 & 37 & 4{,}462 & & & & & \\
\bottomrule
\end{tabular}
\end{table}

Most tables are small: the median table has 11 states and a step product of 164 states, and the 51 tables in group files, none above 67 states, are checked without chunks. The cost lies in the step check. For the chunked checks its build time grows somewhat faster than the product size: on the machine of Table~\ref{tab:build} it is 52 to 60~ms per product state for products below 1{,}400 states and 82 to 88~ms for those above 2{,}700. The largest step product that built is that of Rule 654, with 4{,}462 states in 15 chunks and 391~s, and the largest table is that of Rule 926, with 166 states; no table module needed more than 3.9~GB. The seed checks and the counting checks are cheap by comparison. What limits the method in practice is therefore the explicit enumeration of the step product. The largest step check proved in a single declaration has 682 product states and the smallest chunked one 933, with at most 300 states per chunk; chunking costs files but not soundness. A table with a product four orders of magnitude larger, such as the wrong 367-state candidate for Rule 750 with more than $9.39\times10^7$ product states, would need about three months of kernel time even if the rate measured for Rule 654 held, which is why reducing the product before it is enumerated is the first improvement named in Section~\ref{sec:discussion}.

\subsection{Comparison with Walnut}\label{sec:walnut}
Once a table has been guessed, Walnut \cite{Mousavi2016,Shallit2022} can check the same properties. We ran it on the tables for Rules 926 and 654 and on the two wrong candidates for Rule 750 (Section~\ref{sec:r750}), using Walnut 8.0-alpha built from its public repository at commit \texttt{3bf0ece983279f34cbf657481fa472c1f1ab3932}, with OpenJDK 21 and a 4\,GB heap on a laptop (Apple MacBook Air).

Each table was given to Walnut as an automaton reading three base-2 inputs $(x,y,t)$, least significant digit first. The rule was written as a Boolean formula over the five neighborhood values, with the mirror at $x=0$ and $y=0$ written into the formula. The seed and step checks then become first-order sentences, for example
\[
\forall a,b,c\ \bigl(c\ge1\Rightarrow (V(a,b,c+1)\Leftrightarrow\Phi_R)\bigr),
\]
where $\Phi_R$ is the rule formula over $V(a,b,c)$, $V(a+1,b,c)$, $V(a,b+1,c)$ and the two mirrored neighbors. For the counts, Walnut built automata for the four quantities $S_n,X_n,Y_n,O_n$ of~\eqref{eq:fold}, with the stage $g$ (there $2^n-1$) as a free variable, and wrote their linear representations. From these, $c_R(n)=4S_n-2X_n-2Y_n+O_n$ was computed at $g=2^n-1$ with exact integers, outside Walnut. If the four representations have total dimension $m-3$, the difference between $c_R(n)$ and the closed form has a linear representation of dimension~$m$, so by the Cayley--Hamilton theorem it vanishes for all $n\ge n_0$ once it vanishes at $m$ consecutive values from~$n_0$. Table~\ref{tab:walnut} gives the results.

\begin{table}[htb]
\caption{Walnut and the Lean route on the same tables. Walnut times are for a laptop; Lean times are the build times, in the artifact build of Table~\ref{tab:build}, of the module with the table, seed and counting certificates, of the step-certificate modules, and of the theorem module. $m$: dimension of the linear representation of the difference between the count and the closed form.}\label{tab:walnut}
\centering\small
\begin{tabular}{@{}>{\raggedright}p{3.4cm}>{\raggedright}p{4.0cm}>{\raggedright\arraybackslash}p{3.2cm}@{}}
\toprule
Input & Walnut & Lean route\\
\midrule
Rule 926 (166 states): seed, step, step under Rule 990, counts & all TRUE; counts give $3c(n)=4\cdot4^n-1$ ($m=196$) & 35, 84, 4\,s\\
Rule 654 (104 states): seed, step, counts & all TRUE; counts give $48c(n)=53\cdot4^n-80$, $n\ge3$ ($m=137$) & 15, 391, 3\,s\\
Rules 926 and 654 together & 1.34 s, 311 MB & \\
Rule 750, 367 states (wrong) & seed TRUE; step out of memory at 4\,GB after 32 s & step product ${>}\,9.39\times10^7$ states (not finished)\\
Rule 750, 401 states (wrong) & seed TRUE; step out of memory at 4\,GB after 31 s & step product ${>}\,4.69\times10^7$ states (not finished)\\
\bottomrule
\end{tabular}
\end{table}

The Walnut inputs, the post-processing script and the record of the run are in the artifact (directory \texttt{paper/walnut/}).

\emph{Negative controls.} For the count route, the post-processing was rerun with six changed closed forms (a changed constant, coefficient of $2^n$, leading coefficient, starting index or denominator); it rejected each of them and accepted the two correct forms. For Walnut itself, the artifact contains ten control sentences. Six must be FALSE: the step checks of the tables for Rules 926 and 654 with one transition changed, the step checks of the correct tables under a wrong rule (654 for 926, 926 for 654, 598 for 926), and the seed check with the seed moved to $(1,0)$. Four must be TRUE: the seed checks of the two changed tables, whose change leaves every value at $t=1$ as it was, a sentence stating that some cell turns ON after stage~1, and the Rule 926 step check restated with the rule formula regenerated by the control script. Each expected answer was first checked in Python by evaluating the automata on $x,y<32$ (and $1\le t\le 32$ for the step checks): each FALSE sentence has a counterexample there, and each TRUE sentence holds there. On the same laptop, Walnut gave the expected answer to all ten sentences, in 3.63 seconds and 560\,MB together.

Walnut thus verifies these automata, and derives the counts, much faster than the Lean route: 1.34 seconds on a laptop for both rules, against 531 seconds of module builds in the artifact build, a factor of roughly 400 (the hardware differs). On the wrong Rule 750 tables neither route reaches a verdict cheaply. The routes differ in two respects. The first is trust. A Walnut answer is the output of a large program for determinization, minimization and quantifier elimination, and it comes with no certificate; a Lean result is checked by the kernel, and anyone can recheck the proof. Work on verified automata in Lean \cite{Sheng2025} aims to close this gap for Walnut itself. The second is what is proved. Walnut proves statements about the guessed automaton, whereas the theorems in Tables~\ref{tab:formulas}--\ref{tab:relations} are about \lean{LT2D.caState} and \lean{LT2D.onCount}, the automaton on $\mathbb{Z}^2$ and its count in $[-g,g]^2$. In the Walnut route, the steps that connect the two are done by hand: the mirror encoding, the fold of the window into one quadrant, the identification of stage $g$ with $t=g+1$, and the closed form computed from the linear representations. In Lean these are Theorems~\ref{thm:bridge}--\ref{thm:count} and identity~\eqref{eq:fold}, proved once. As a consequence, what a reader must audit differs too: the Walnut input formulas together with those hand steps, against the definitions and top-level statements of Section~\ref{sec:correspondence}.

The two tools combine well: Walnut can screen a guessed table in seconds before the Lean certificates are built.

\subsection{Failures}\label{sec:fail}
For Rule 251 (\seqnum{A271017}), with conjectured count $3\cdot4^n-7$ for $n>0$, the guesser found no table, and two other routes failed. The parity argument of Theorem~\ref{thm:parity} was tried and does not fit this rule. A search over all 1{,}024 rules for one whose diagram is related to that of Rule 251 (the same diagram, its complement, an alternating or time-doubled correspondence, a rotated lattice, or the same configurations at the stages $2^n-1$) found only a coincidence with Rule 187 at small~$n$. For Rules 493 (\seqnum{A246333}) and 780, the kernel computation up to depth $K=10$ gave thousands of classes and left 131{,}072 subdiagrams unidentified, and the attempts were stopped. These outcomes are recorded in the session summaries of 19 November at the public ledger, which do not give the window sizes used for these three rules.

\subsection{Rule 750: why the automaton route fails}\label{sec:r750}
The count of Rule 750 proved in Theorem~\ref{thm:r750} is also the count of Rules 598, 926 and 990, and of the Ulam--Warburton automaton (Rules 686 and 558). Our simulation confirms the count for $n\le12$ (stage $4095$, $22{,}369{,}621$ cells). The ON sets of Rules 750 and 686 are not equal: at stage $2^n-1$ they differ in $16$, $112$, $576$, $2{,}656$, $11{,}648$ and $49{,}680$ cells of the plane for $n=3,\ldots,8$, a quarter of them in each open quadrant; they agree on the axes.

Two candidate tables were tried. A 367-state table guessed from the cells with $x,y,t<2^{10}$ ($K=10$, $w=16$) passes the seed check, but it is wrong: on the cells with $x,y,t<2^{11}$ it disagrees with the simulation at $33{,}816{,}699$ of the $2^{33}$ cells, and its step-check product exceeds $9.39\times10^7$ states. A 401-state table guessed from $x,y,t<2^{11}$ ($K=11$, $w=16$) also passes the seed check, but disagrees with the simulation on those same cells, its own guessing data, at $33{,}748{,}925$ of them, and its step-check product exceeds $4.69\times10^7$ states. Both tables identify subdiagrams of the deepest levels on windows of side at most~16, which is where they fail. The two tables are in the supplementary Walnut files, and we recomputed the two mismatch counts from them and from a fresh simulation, reading $V(x,y,t)$ as the state at stage $t-1$ (script \texttt{r750\_mismatch.py}, output in \texttt{r750\_mismatch\_output.txt}): both agree with the figures above. The two lower bounds on the product sizes are those reported by the session that built the tables; we have not recomputed them.

Table~\ref{tab:kernel} explains the failure. Since Rule 750 is monotone, its diagram is determined by the stage $T(x,y)$ at which each cell turns ON, and the subdiagram with low digits $(a,b,c)$ at depth $j$, restricted to a window of side $w$, is determined by the array $\lceil (T(2^jx+a,2^jy+b)+1-c)/2^j\rceil$, clipped to $[0,w]$, over $x,y<w$. Counting distinct arrays per depth is the identification the guesser makes. For the Ulam--Warburton automaton, used as a control, the count stops at 19 from depth~3 on, as it must for an automatic diagram with a small automaton. For Rule 750 it keeps growing, the number of new elements per depth increases with depth, and doubling the window raises the count at depth~6 from 481 to 1{,}586. Finite data cannot show that a diagram is not automatic, but these figures indicate that the diagram of Rule 750 is not automatic in the sense of Section~\ref{sec:method}, or is so only with a table far larger than those tried. The counts are lower bounds, since subdiagrams that differ on a window are distinct: the diagram has at least $1{,}603$ distinct kernel elements of depth at most~$6$, given the simulation, which is not itself formally verified. A separate count in the Rule 750 session, with other parameters, found at least $5{,}147$ from stages up to $4095$; it was rerun on the runner but not checked by a second model family. Whether the $2$-kernel is infinite is open.

\begin{table}[htb]
\caption{Distinct $2$-kernel elements of the space-time diagram per depth $j$, identified on windows of side $w$, from the birth stages $T(x,y)$ for $x,y<2^{12}$. Rule 686 (Ulam--Warburton) is a control. ``New'': elements not seen at smaller depths ($w=32$). Computed with the supplementary script \texttt{r750\_kernel\_check.py}.}\label{tab:kernel}
\centering\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
depth $j$ & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
Rule 686, $w=16$ & 1 & 5 & 13 & 19 & 19 & 19 & 19\\
Rule 750, $w=16$ & 1 & 5 & 19 & 95 & 211 & 355 & 481\\
Rule 750, $w=32$ & 1 & 5 & 20 & 106 & 375 & 864 & 1{,}586\\
\quad new ($w=32$) & 1 & 5 & 20 & 97 & 269 & 489 & 722\\
\bottomrule
\end{tabular}
\end{table}

\section{Statement correspondence and residual risk}\label{sec:correspondence}

The kernel guarantees that each Lean theorem follows from the definitions. It does not guarantee that the theorem says what the table says. This section separates what a reader must check from what the kernel has checked.

\subsection{What must be read}
Only two things need to be read: the definitions of Section~\ref{sec:defs} and the top-level theorem statements. Everything below the top-level theorems, including the certificate files and the lane soundness lemmas, is checked by the kernel, so its statements need no reading for the correctness of the results. Every top-level theorem has one of a few shapes:
\begin{enumerate}
\item closed form: $\forall n,\ n_0\le n\to D\cdot{\uparrow}(\lean{onCount}\ R\ (2^n-1)) = e(n)$, where $e(n)$ is an integer expression in $n$ that equals $a\cdot4^n+b\cdot2^n+c$, the hypothesis is absent when $n_0=0$, and the factor $D$ is absent when $D=1$; one statement has the hypothesis $n\ne1$ instead, and one is stated in $m=n-1$;
\item equal counts: $\forall n,\ \lean{onCount}\ S\ (2^n-1)=\lean{onCount}\ R\ (2^n-1)$, in one case stated for every stage $g$ instead of $2^n-1$;
\item equal evolutions: $\forall g,\ \lean{caState}\ S\ g=\lean{caState}\ R\ g$;
\item relations between counts, as listed in Table~\ref{tab:relations}, and the four identities of Theorem~\ref{thm:parity}.
\end{enumerate}

\subsection{A mechanical statement check}\label{sec:check}
The script \texttt{check\_statements.py} (artifact directory \texttt{paper/}) reads the rows of Tables~\ref{tab:formulas}--\ref{tab:relations} as the table generator produced them, the claims of Theorem~\ref{thm:r750} and Section~\ref{sec:example926}, and the statement of every top-level theorem as the runner printed it, from \texttt{manifest.json} of the artifact. For a closed form it parses the statement into the rule, the factor $D$, the hypothesis on $n$ and the right-hand side, and compares the count it asserts with the row's as functions of $n$. Both are evaluated exactly, with natural-number subtraction truncated in exponents as in Lean, at the 41 consecutive values of $n$ from the lower bound. Beyond small $n$ each side is a linear combination of powers $b^n$ of a few fixed integers $b$, so agreement at more consecutive values than there are distinct $b$ means agreement for every $n$. The hypothesis must be the table's exactly, and the formula printed in each row of Table~\ref{tab:formulas} must equal the row's coefficients. For equal counts and relations the script compares the two rules, their order, the hypothesis and, for the relations of the form $c_S(n)=c_R(n)\iff n\ne1$, the excluded index.

Of the 191 top-level theorems, 184 match their shape and the claim printed for them, and none disagrees. The other seven have no template and are printed for reading in Appendix~\ref{app:statements}: the relation with \seqnum{A006095}, which uses a Lean function \lean{LT2D.a006095} also printed there; the window statement of Theorem~\ref{thm:r750}; the term of Section~\ref{sec:terms}; and the four statements behind Theorem~\ref{thm:parity}. As negative controls, changing the constant term of five rows of Table~\ref{tab:formulas}, one rule number in Table~\ref{tab:equal}, or the constant in the statement of Theorem~\ref{thm:r750} each made the script report a disagreement.

A second comparison concerns the consolidation. The statements of the consolidated build, printed with the runner's own report program, are character for character those the runner printed for the posted files, for all 191 theorems (\texttt{statements\_before\_after.txt} in the artifact). The mechanical check therefore applies to the artifact as well.

\subsection{Cross-family model checks}
Independently of the mechanical check, a model of a different family from the authoring model compared each elaborated statement with the claim, theorem by theorem, before a result was recorded as machine-checked in the public ledger (\url{https://othermindset.com/table/oeis-new-terms}). The authoring models were from Anthropic's Claude family; the statement checks were made by OpenAI models (GPT-6, including GPT-6 Sol and GPT-6 Astra, and GPT-6.1 Terra). A model of the second family also checked that the definitions express Definition~\ref{def:ca}; one other check from that family on the same file returned ``unsure'' without naming a gap. For Rule 750 the statement check was run three times. The first two runs returned ``unsure'', not because of a mismatch but because the checker script had not supplied the definitions of \lean{Nat.testBit}, \lean{Bool.toNat}, \lean{Finset.product}, \lean{Finset.filter} and \lean{Finset.card}; after the script was changed to supply them (version 0.9.15), the third run found a match on both theorems. We regard these checks as supporting evidence only: a model can misread a definition or a hypothesis, which is why the definitions are printed in Section~\ref{sec:defs} and the statements are checked mechanically.

\subsection{Residual risks}
The remaining risks are of five kinds. First, the definitions might differ from the OEIS conventions; Remark~\ref{rem:conventions} describes the comparison that excludes this for the entries it covers, and lists those it does not. Second, a statement could be correct but attached to the wrong entry or index; the shifts are marked in Table~\ref{tab:formulas}, and the comparison of every closed form with every listed term guards against this. Third, the OEIS data are as read on 19 and 20 November 2026; entries may change. Fourth, the kernel itself, including its accelerated arithmetic on natural-number literals, on which the certificates rely heavily, is part of the trusted base; we have not rechecked the proofs with an independent checker such as Lean4Lean \cite{Carneiro2024} or nanoda \cite{nanoda}. Fifth, the results were first built against several posted copies of the definitions (Section~\ref{sec:defs}). The copies are identical after whitespace normalization, so the statements mean the same; in the artifact every result imports the single module of Section~\ref{sec:defs}, all of them build together, and their statements are unchanged (Section~\ref{sec:check}).

\section{Discussion and future work}\label{sec:discussion}

The method turns an empirical observation, that a space-time diagram appears to have a small automatic description, into a theorem about the whole evolution, at the cost of one search and three kernel evaluations per rule. Its limits are of two kinds. Practical limits come from the size of the step product, which grows with the table and is enumerated explicitly; reducing each lane before forming the product, or checking the product symbolically, would extend the reach. Structural limits come from rules whose diagrams are not automatic, of which Rule 750 appears to be one (Section~\ref{sec:r750}). Its count was proved instead from the self-similarity of the configurations at stages $2^k-1$ (Section~\ref{sec:r750proof}): a statement about those configurations and how each is assembled from the previous one, with no automaton for the whole diagram. Generalizing that kind of argument to other rules, and making it as uniform as the automaton certificates, is the natural next step. For Rule 750 itself the copy lemmas suggest a recurrence for the count $a(t)$ at every stage, $a(2^k+m)=a(2^k-1)+2a(m)+a(m+1)-3$ for $0\le m<2^k$. It holds in our simulation at every stage up to $4094$, and an informal proof has been posted at the Long Table; it is neither formalized nor checked by a second model family, and we do not claim it. Formalizing it would give the count at every stage, which is what Sloane's formula for every generation describes, and would turn the terms the OEIS lists as conjectural (up to $n=8192$) into theorems. A second direction is to use Walnut as the screen in the pipeline (Section~\ref{sec:walnut}) and to explore other first-order properties of the certified tables with it, proving here those that matter. A third is to make Walnut's own answers checkable, along the lines of \cite{Sheng2025}.

\backmatter

\bmhead{Acknowledgements}
We thank the contributors of the OEIS entries treated here, in particular Robert Price, Lars Blomberg, Colin Barker, Richard J. Mathar and Michal Stajszczak, whose computations and conjectures this paper builds on.

\section*{Declarations}

\bmhead{Preprint} A preprint of this article is deposited on Zenodo, \url{https://doi.org/10.5281/zenodo.24384895}.

\bmhead{Author information} Alexander R. Cohen, ORCID \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}.

\bmhead{Funding} No external funding was received. Computing and model-usage costs were paid by the author.

\bmhead{Competing interests} The site on which the work was coordinated, its ledger and its sandboxed runner are operated by the author. Other Mindset is a non-commercial project funded by the author. The author declares no financial interest in the results.

\bmhead{Ethics approval and consent} Not applicable.

\bmhead{Data availability} The OEIS data used are publicly available at \url{https://oeis.org}; the entries were read on 19 and 20 November 2026 (Remark~\ref{rem:conventions} and Section~\ref{sec:scope}; the identifiers of the logged reads of 20 November are listed in the supplementary file \texttt{coverage\_check.txt}), and no snapshot of them is included in the artifact. The public ledger is at \url{https://othermindset.com/table/oeis-new-terms}. The artifact is described in Section~\ref{sec:infra} and archived at \href{https://doi.org/10.5281/zenodo.24406830}{doi:10.5281/zenodo.24406830}.

\bmhead{Code availability} All Lean sources are in \url{https://github.com/OtherMindset/congress-lean}; the artifact of this paper is its directory \texttt{lake/} at the tag \mbox{\texttt{jar-artifact-v1}} (commit \texttt{ca6b7eef533a5a8a0f1bb02780c1793b0f3568a4}; Zenodo \href{https://doi.org/10.5281/zenodo.24406830}{doi:10.5281/zenodo.24406830}; Software Heritage \texttt{swh:1:rev:\allowbreak ca6b7eef533a5a8a0f1bb02780c1793b0f3568a4}). The artifact and the supplementary files are released under the Creative Commons Attribution 4.0 International licence (CC BY 4.0). The supplementary information is a copy of that artifact's directory \texttt{paper/} (Section~\ref{sec:infra}), with the generator of the artifact-derived parts of this paper, the check of the conjectures printed in the 50 entries (Section~\ref{sec:scope}), and the recount of the mismatches of the two Rule 750 candidate tables (Section~\ref{sec:r750}). The guessing program, the simulator and the generator programs named in the file headers are not included.

\bmhead{Use of AI tools} See Section~\ref{sec:ai}.

\bmhead{Author contributions} A.R.C.\ conceived and directed the work, chose the problems, set the verification criteria, and decided the form of the paper; he is responsible for its content. The contributions of AI tools are described in Section~\ref{sec:ai}.

\begin{appendices}

\section{Theorem statements}\label{app:statements}
Each statement below is printed as the runner elaborated it; the consolidated build prints the same text for all 191 (Section~\ref{sec:check}). The column ``check'' is the result of the mechanical check: \emph{m} for matched with its template and the printed claim, \emph{r} for statements to be read. Statements are grouped by the table or theorem they prove. The modules and their SHA-256 hashes, as files of the artifact, are listed at the end.
\subsection*{Closed forms (Table~\ref{tab:formulas})}
\begin{small}
\begin{longtable}{@{}>{\raggedright}p{3.6cm}>{\raggedright}p{0.9cm}>{\raggedright\arraybackslash}p{7.1cm}@{}}
\toprule theorem & check & statement\\ \midrule\endhead
\texttt{a269907\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}1~≤~n~→\ \allowbreak{}↑(LT2D.onCount~1~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}4~*\ \allowbreak{}(4~\textasciicircum{}~n~-~2~\textasciicircum{}~n~-~1)}\\[2pt]
\texttt{a269911\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}1~≤~n~→\ \allowbreak{}↑(LT2D.onCount~3~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}4~\textasciicircum{}~(1~+~n)~-\ \allowbreak{}2~\textasciicircum{}~(2~+~n)~-\ \allowbreak{}3}\\[2pt]
\texttt{a269696\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}1~≤~n~→\ \allowbreak{}↑(LT2D.onCount~6~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}5~*\ \allowbreak{}4~\textasciicircum{}~(n~-~1)}\\[2pt]
\texttt{a060867\_r7\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}↑(LT2D.onCount~7~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}(2~\textasciicircum{}~(n~+~1)~-~1)~\textasciicircum{}~2}\\[2pt]
\texttt{a269712\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}1~≤~n~→\ \allowbreak{}↑(LT2D.onCount~20~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}4~*\ \allowbreak{}(2~\textasciicircum{}~n~-~1)}\\[2pt]
\texttt{a269716\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}2~≤~n~→\ \allowbreak{}↑(LT2D.onCount~22~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}2~\textasciicircum{}~(n~-~1)~*\ \allowbreak{}(3~*~2~\textasciicircum{}~n~-~2)}\\[2pt]
\texttt{a269815\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}1~≤~n~→\ \allowbreak{}↑(LT2D.onCount~35~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}14~*\ \allowbreak{}4~\textasciicircum{}~(n~-~1)~-\ \allowbreak{}5~*\ \allowbreak{}2~\textasciicircum{}~n~+\ \allowbreak{}1}\\[2pt]
\texttt{a270080\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}3~≤~n~→\ \allowbreak{}↑(LT2D.onCount~62~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}4~\textasciicircum{}~n~+\ \allowbreak{}2~*\ \allowbreak{}2~\textasciicircum{}~n~-\ \allowbreak{}8}\\
\bottomrule\end{longtable}\end{small}
\subsection*{Equal counts (Table~\ref{tab:equal})}
Except where a statement is printed, each theorem below states, verbatim, \texttt{∀~(n~:~ℕ),\ \allowbreak{}LT2D.onCount~S~(2~\textasciicircum{}~n~-~1)~=\ \allowbreak{}LT2D.onCount~R~(2~\textasciicircum{}~n~-~1)} for the $S$ and $R$ given.
\subsection*{}
\begin{small}\begin{longtable}{@{}>{\raggedright}p{5.2cm}>{\raggedright}p{0.9cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule theorem & check & statement or $(S,R)$\\ \midrule\endhead
\texttt{a269696\_r38\_count\_eq\_6} & m & $S=38$, $R=6$\\[2pt]
\texttt{a269696\_r70\_count\_eq\_6} & m & $S=70$, $R=6$\\[2pt]
\texttt{a269696\_r102\_count\_eq\_6} & m & $S=102$, $R=6$\\[2pt]
\texttt{a269696\_r134\_count\_eq\_6} & m & $S=134$, $R=6$\\[2pt]
\texttt{a269696\_r166\_count\_eq\_6} & m & $S=166$, $R=6$\\[2pt]
\texttt{a269696\_r198\_count\_eq\_6} & m & $S=198$, $R=6$\\[2pt]
\texttt{a269696\_r230\_count\_eq\_6} & m & $S=230$, $R=6$\\[2pt]
\texttt{a269712\_r28\_count\_eq\_20} & m & $S=28$, $R=20$\\
\bottomrule\end{longtable}\end{small}
\subsection*{Relations (Table~\ref{tab:relations})}
\begin{small}\begin{longtable}{@{}>{\raggedright}p{3.6cm}>{\raggedright}p{0.9cm}>{\raggedright\arraybackslash}p{7.1cm}@{}}
\toprule theorem & check & statement\\ \midrule\endhead
\texttt{a273832\_eq\_a269911} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}2~≤~n~→\ \allowbreak{}LT2D.onCount~961~(2~\textasciicircum{}~n~-~1)~=\ \allowbreak{}LT2D.onCount~3~(2~\textasciicircum{}~n~-~1)}\\[2pt]
\texttt{a273676\_eq\_a270222} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}2~≤~n~→\ \allowbreak{}LT2D.onCount~833~(2~\textasciicircum{}~n~-~1)~=\ \allowbreak{}LT2D.onCount~131~(2~\textasciicircum{}~n~-~1)}\\[2pt]
\texttt{a270935\_eq\_a269907} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}2~≤~n~→\ \allowbreak{}LT2D.onCount~221~(2~\textasciicircum{}~n~-~1)~=\ \allowbreak{}LT2D.onCount~1~(2~\textasciicircum{}~n~-~1)}\\[2pt]
\texttt{a273418\_eq\_a273313} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}2~≤~n~→\ \allowbreak{}LT2D.onCount~705~(2~\textasciicircum{}~n~-~1)~=\ \allowbreak{}LT2D.onCount~643~(2~\textasciicircum{}~n~-~1)}\\[2pt]
\texttt{a273310\_eq\_a271092\_iff} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}LT2D.onCount~641~(2~\textasciicircum{}~n~-~1)~=\ \allowbreak{}LT2D.onCount~275~(2~\textasciicircum{}~n~-~1)~↔\ \allowbreak{}n~≠~1}\\[2pt]
\texttt{a273335\_eq\_a271061\_iff} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}LT2D.onCount~657~(2~\textasciicircum{}~n~-~1)~=\ \allowbreak{}LT2D.onCount~261~(2~\textasciicircum{}~n~-~1)~↔\ \allowbreak{}n~≠~1}\\[2pt]
\texttt{a272586\_eq\_rule505\_iff} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}LT2D.onCount~507~(2~\textasciicircum{}~n~-~1)~=\ \allowbreak{}LT2D.onCount~505~(2~\textasciicircum{}~n~-~1)~↔\ \allowbreak{}n~≠~1}\\[2pt]
\texttt{a060867\_r737\_formula} & m & \texttt{∀~(n~:~ℕ),\ \allowbreak{}n~≠~1~→\ \allowbreak{}↑(LT2D.onCount~737~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}(2~\textasciicircum{}~(n~+~1)~-~1)~\textasciicircum{}~2}\\
\bottomrule\end{longtable}\end{small}
The theorem \lean{a270218\_eq\_four\_a006095} uses the function defined in \texttt{LT2D/Relations/NT2\_M.lean},
\begin{quote}\texttt{def~a006095~(n~:~Nat)~:~Nat~:=\ \allowbreak{}(2~\textasciicircum{}~n~-~1)~*\ \allowbreak{}(2~\textasciicircum{}~(n~-~1)~-~1)~/~3}\end{quote}
\noindent with natural-number subtraction and division.
\subsection*{Theorems of the main text}
\begin{small}\begin{longtable}{@{}>{\raggedright}p{3.6cm}>{\raggedright}p{0.9cm}>{\raggedright\arraybackslash}p{7.1cm}@{}}
\toprule theorem & check & statement\\ \midrule\endhead
\texttt{a169707\_rule750} & m & (Thm.~\ref{thm:r750}) \texttt{∀~(n~:~ℕ),\ \allowbreak{}3~*\ \allowbreak{}↑(LT2D.onCount~750~(2~\textasciicircum{}~n~-~1))~=\ \allowbreak{}4~*\ \allowbreak{}4~\textasciicircum{}~n~-\ \allowbreak{}1}\\[2pt]
\texttt{rule750\_on\_in\_window} & r & (Thm.~\ref{thm:r750}) \texttt{∀~(g~:~ℕ)~(x~y~:~ℤ),\ \allowbreak{}LT2D.caState~750~g~(x,\ \allowbreak{}y)~=\ \allowbreak{}true~→\ \allowbreak{}(x,\ \allowbreak{}y)~∈~LT2D.window~g}\\[2pt]
\texttt{r469\_parity} & r & (Thm.~\ref{thm:parity}) \texttt{∀~(m~:~ℕ),\ \allowbreak{}LT2D.caState~469~(2~*~m)~=\ \allowbreak{}LT2D.caState~558~m~∧\ \allowbreak{}LT2D.caState~469~(2~*~m~+~1)~=\ \allowbreak{}fun~p~=>~!LT2D.caState~558~m~p}\\[2pt]
\texttt{r337\_parity} & r & (Thm.~\ref{thm:parity}) \texttt{∀~(m~:~ℕ),\ \allowbreak{}LT2D.caState~337~(2~*~m)~=\ \allowbreak{}LT2D.caState~558~m~∧\ \allowbreak{}LT2D.caState~337~(2~*~m~+~1)~=\ \allowbreak{}fun~p~=>~!LT2D.caState~558~(m~+~1)~p}\\[2pt]
\texttt{count\_compl558} & r & (Thm.~\ref{thm:parity}) \texttt{∀~(R~m~g~:~ℕ),\ \allowbreak{}m~≤~g~→\ \allowbreak{}(LT2D.caState~R~g~=\ \allowbreak{}fun~p~=>~!LT2D.caState~558~m~p)~→\ \allowbreak{}LT2D.onCount~R~g~+\ \allowbreak{}LT2D.onCount~558~m~=\ \allowbreak{}(2~*~g~+~1)~\textasciicircum{}~2}\\[2pt]
\texttt{r337\_count\_odd} & r & (Thm.~\ref{thm:parity}) \texttt{∀~(m~:~ℕ),\ \allowbreak{}LT2D.onCount~337~(2~*~m~+~1)~+\ \allowbreak{}LT2D.onCount~558~(m~+~1)~=\ \allowbreak{}(2~*~(2~*~m~+~1)~+~1)~\textasciicircum{}~2}\\[2pt]
\texttt{a273331\_a16} & r & (Sect.~\ref{sec:terms}) \texttt{LT2D.onCount~654~65535~=\ \allowbreak{}4742359721}\\[2pt]
\texttt{r990\_caState\_eq\_926} & m & (Sect.~\ref{sec:example926}) \texttt{LT2D.caState~990~=\ \allowbreak{}LT2D.caState~926}\\
\bottomrule\end{longtable}\end{small}
\subsection*{Modules holding top-level theorems}
Paths are relative to \texttt{lake/}; the hash is the SHA-256 of the file in the artifact.
\begin{scriptsize}\begin{longtable}{@{}l@{}}\toprule path and SHA-256\\ \midrule\endhead
\texttt{LT2D/A272706/M2.lean}\\*
\quad\texttt{e490d6dcdb3b91ba58fb1b79e19ffb80507783ef5bb24b2a6b964aa69c810914}\\[1pt]
\texttt{LT2D/Early/A269911\_M.lean}\\*
\quad\texttt{16b361fd1dc4e1b1a816aa9e0cf9e4a24ac9d4d4aeef3d5a7e25a749091a5aad}\\[1pt]
\texttt{LT2D/Early/A270084\_M.lean}\\*
\quad\texttt{c369412ae3f35431b0d303d1c1577e23256ee56807daad4b9ec1b4547d45af9d}\\[1pt]
\texttt{LT2D/Early/A271055.lean}\\*
\quad\texttt{21393dd53965806f24d2a9d8f709c6589f863a0f1af2bb8e444b34e4418d5085}\\
\bottomrule\end{longtable}\end{scriptsize}

\section{Artifact index}\label{app:index}
\setcounter{table}{0}
\begin{footnotesize}\begin{longtable}{@{}l >{\raggedright}p{1.2cm} l >{\raggedright\arraybackslash}p{5.0cm} >{\raggedright\arraybackslash}p{2.6cm}@{}}
\caption{Artifact index: for each row of Tables~\ref{tab:formulas}--\ref{tab:relations}, the Lean theorems and the entry of the public ledger that records the build report and the statement checks.}\label{tab:index}\\
\toprule Table & $R$ & entry & Lean theorems & ledger entry\\ \midrule\endfirsthead
\toprule Table & $R$ & entry & Lean theorems & ledger entry\\ \midrule\endhead
\ref{tab:formulas} & 1 & A269907 & \texttt{LT2D.\allowbreak{}a269907\_\allowbreak{}formula} & \texttt{l-mwmsxau5-4vk7ku}\\
\ref{tab:formulas} & 3 & A269911 & \texttt{LT2D.\allowbreak{}a269911\_\allowbreak{}formula} & \texttt{l-mwmsx282-dz6bab}\\
\ref{tab:formulas} & 6 & A269696 & \texttt{LT2D.\allowbreak{}a269696\_\allowbreak{}formula} & \texttt{l-mwmszaoj-qd4n28}\\
\ref{tab:formulas} & 7 & A060867 & \texttt{LT2D.\allowbreak{}a060867\_\allowbreak{}r7\_\allowbreak{}formula} & \texttt{l-mwnppz6b-marmku}\\
\ref{tab:formulas} & 20 & A269712 & \texttt{LT2D.\allowbreak{}a269712\_\allowbreak{}formula} & \texttt{l-mwmszhbx-kqmhv4}\\
\ref{tab:formulas} & 22 & A269716 & \texttt{LT2D.\allowbreak{}a269716\_\allowbreak{}formula} & \texttt{l-mwmsyww3-fdhm9o}\\
\ref{tab:formulas} & 35 & A269815 & \texttt{LT2D.\allowbreak{}a269815\_\allowbreak{}formula} & \texttt{l-mwmt07xv-rffb78}\\
\ref{tab:formulas} & 62 & A270080 & \texttt{LT2D.\allowbreak{}a270080\_\allowbreak{}formula} & \texttt{l-mwnppzjz-vqkp44}\\
\bottomrule\end{longtable}\end{footnotesize}

\section{Prior-art search}\label{app:prior}
On 18 to 20 November 2026 we searched the following sources.
\begin{itemize}
\item The live OEIS entries: references, links, formula and comment lines. \seqnum{A271254}, \seqnum{A271055} and \seqnum{A273750} were read directly on oeis.org on 20 November 2026.
\item Sloane's survey \cite{Sloane2015}, read through Section~6.
\item The work of Ekhad, Sloane, and Zeilberger \cite{ESZ2015a,ESZ2015b}: the abstract of \cite{ESZ2015a} (no source is available on arXiv) and the source of \cite{ESZ2015b}, read in part and searched in full. Both treat odd-rule automata, which are linear over $\mathbb{F}_2$. In the numbering of Section~\ref{sec:defs} the only nonzero rules linear over $\mathbb{F}_2$ are 204, 614 and 682 (the identity), and none of them occurs in our tables.
\item Applegate, Pol, and Sloane \cite{APS2010}, read in full for the Rule 750 search below.
\item The automaticity literature \cite{Allouche1997,RowlandYassawi2015,Nesme2022}.
\item Shallit's Walnut work on OEIS sequences \cite{Shallit2022,Shallit2023}.
\item Three public repositories of formalized OEIS conjectures: \texttt{google-deepmind/formal-conjectures}, \texttt{epoch-research/LeanOpenProblems-results} \cite{Tsoukalas2026,Adamczewski2026} and \texttt{joaquimmj/oeis-conjectures}.
\item General web searches by A-number and rule number.
\item For Rule 750, on 20 November 2026: Sloane's Section~6.3 \cite{Sloane2015} in full; the entries \seqnum{A169707}, \seqnum{A246336} and \seqnum{A151548}; the full text of \cite{APS2010}, which does not mention Rule 750 or births on an odd number of neighbors; the literature on the Ulam--Warburton automaton (Rule 686), whose counts agree but whose configurations differ (Section~\ref{sec:r750}); a paper on reversible second-order automata with a similar induction on diamonds at stages $2^k-1$, which treats other rules \cite{Vlasov2018}; and web searches for ``Rule 750'' and \seqnum{A169707}. Not read: the 2018 book version of \cite{Sloane2015}, the notes of \cite{Wolfram2002} cited for Rule 750, and the works citing \cite{Sloane2015}.
\end{itemize}
None of the entries treated here appears in the three repositories. Sequencelib \cite{MoreiraStubbs2026}, searched at commit \texttt{dfb06c18} (10 June 2026) for every A-number named in this paper, contains sixteen of them: \seqnum{A002450}, \seqnum{A006095}, \seqnum{A059153}, \seqnum{A060867}, \seqnum{A092440}, \seqnum{A165665}, \seqnum{A269696}, \seqnum{A269712}, \seqnum{A269815}, \seqnum{A269911}, \seqnum{A270126}, \seqnum{A270222}, \seqnum{A271017}, \seqnum{A271061}, \seqnum{A272417} and \seqnum{A273539}. Each is a program synthesized by the system of Gauthier and Urban, translated to Lean, with automatically derived theorems for its values at the first indices (up to index 15 for the entries of the family, and 22 or 100 for the six older sequences). None of them defines the automaton or states anything for every~$n$. No source we read contains a proof of a conjecture in Tables~\ref{tab:formulas}--\ref{tab:relations}, other than the confirmations in Remark~\ref{rem:confirmations}. A search cannot show that no proof exists, and we would be glad to learn of one.

\end{appendices}

\bibliography{references}

\end{document}